\documentclass[11pt,twoside]{amsart}
\usepackage[a4paper,inner=3.0cm,outer=2.5cm,top=2.8cm,bottom=2.8cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz-cd}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[pagebackref]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{aliascnt}
\usepackage[protrusion=true,expansion=false]{microtype}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=blue!45!black,
  urlcolor=blue!55!black,
  pdftitle={Gersten exactness with invertible coefficients for excellent regular local surfaces},
  pdfauthor={Niels Feld},
  bookmarksnumbered=true
}
\renewcommand*{\backrefalt}[4]{%
  \ifcase #1\relax
  \or {\footnotesize\textup{[p.~#2]}}%
  \else {\footnotesize\textup{[pp.~#2]}}%
  \fi}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\hgt}{ht}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\cofib}{cofib}
\newcommand{\Z}{\mathbf Z}
\newcommand{\stackstag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\textup{Tag~#1}}}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\title[Gersten exactness for excellent regular local surfaces]
{Gersten exactness with invertible coefficients\\
for excellent regular local surfaces}
\author[Niels Feld]{Niels Feld$^{*}$}
\thanks{$^{*}$See the AI disclosure in \cref{sec:ai}.}
\address{IRMAR, University of Rennes, 263 Avenue G\'en\'eral Leclerc,
35000 Rennes, France}
\email{\href{mailto:niels.feld@univ-rennes.fr}{niels.feld@univ-rennes.fr}}
\date{18 November 2026}

\begin{document}
\begin{abstract}
Let $R$ be an excellent regular local ring of dimension two, and let
$N\geq2$ be a natural number invertible in $R$. We prove exactness of
the augmented Gersten complex for $K(R;\Z/N)$ in every degree.
More generally, it suffices that the normalization of every reduced
closed curve in $\Spec R$ be finite. The proof applies to ramified
mixed-characteristic rings without a henselianity assumption.
With coefficients of invertible order, we first prove that
pushforward from a Cartier divisor on the spectrum of a
noetherian semilocal ring annihilates every class coming from
connective $K$-theory. For a curve in $\Spec R$,
we then place its normalization and auxiliary regular curves as
transverse Cartier divisors on a finite $R$-scheme. A third curve
carries a prescribed residue class, and a quotient of the two
divisor equations moves that residue to an auxiliary curve.
The residues on the auxiliary curves cancel after transfer to
the residue field of $R$. These constructions prove generic
injectivity; vanishing of the closed-point pushforward then
gives the full complex.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

For a regular local ring $R$, Gersten's conjecture concerns the
exactness of the complex obtained from the codimension filtration in
algebraic $K$-theory. This paper treats regular local rings of
dimension two with finite coefficients of invertible order.
For a scheme $X$, let $K(X)$ denote nonconnective
algebraic $K$-theory of perfect complexes and let
$K^{\mathrm{cn}}(X)$ denote its connective cover.
For a natural number $N\geq2$ and $n\in\Z$, we use
\[
 K(X;\Z/N)=\cofib\bigl(N:K(X)\longrightarrow K(X)\bigr),
 \qquad K_n(X;\Z/N)=\pi_nK(X;\Z/N).
\]
Thus $K_n(X;\Z/N)$ includes the contribution from the $N$-torsion in
$K_{n-1}(X)$.
For a noetherian scheme $X$, let $G(X)$ denote the connective
$K$-theory spectrum of coherent modules. We use the same cofiber
convention to define $G_q(X;\Z/N)$ for $q\in\Z$.

\newpage

\begin{theorem}\label{thm:surface-gersten}
Let $(R,\mathfrak m,k)$ be a noetherian regular local ring of
dimension two, with fraction field $F$. Suppose that the normalization
of every reduced closed curve in $\Spec R$ is finite. In particular,
this hypothesis holds if $R$ is Nagata, and hence if $R$ is excellent.

For every natural number $N\geq2$ invertible in $R$ and every $n\in\Z$, the
augmented Gersten complex
\begin{equation}\label{eq:main-gersten}
\begin{aligned}
0\longrightarrow K_n(R;\Z/N)&\longrightarrow K_n(F;\Z/N)
 \longrightarrow
 \bigoplus_{\hgt\mathfrak p=1}
 K_{n-1}\bigl(\kappa(\mathfrak p);\Z/N\bigr)\\
 &\longrightarrow K_{n-2}(k;\Z/N)\longrightarrow0
\end{aligned}
\end{equation}
is exact. The differentials are the localization differentials of
Quillen's codimension filtration.
\end{theorem}

Here a reduced closed curve is a nonempty reduced closed subscheme all of
whose irreducible components have dimension one. A quotient of a Nagata ring is Nagata, a quasi-excellent ring
is Nagata, and the normalization of a Nagata scheme is finite;
this explains the Nagata and excellent cases
\cite[\stackstag{032T}, \stackstag{07QV}, \stackstag{035S}]{Stacks}.

\subsection*{Relation with earlier results}

Quillen proved the integral Gersten conjecture for regular local
rings essentially of finite type over a field
\cite[\S7, Theorem~5.11]{Quillen}.
Panin proved the integral conjecture for arbitrary equicharacteristic
regular local rings
\cite[Theorem~A]{Panin}.
In mixed characteristic, Gillet proved the Gersten conjecture for
discrete valuation rings with coefficients of order prime to the residue
characteristic \cite{Gillet}. Together with the relative theorem
of Gillet and Levine \cite[Corollary~6]{GilletLevine}, this gives
full exactness for regular local rings essentially smooth over a
discrete valuation ring with such coefficients.
Geisser and Levine supplied the residue-characteristic-primary case,
and hence arbitrary finite coefficients in this smooth setting
\cite[Theorem~8.2]{GeisserLevine}.
Skalit obtained full finite-coefficient exactness for arbitrary
unramified regular local rings \cite[Corollary~5.7]{Skalit}.
With coefficients of order invertible in a discrete valuation
ring $V$, applying the approximation and localization argument of
\cite[Proposition~5.1, the proof of Theorem~5.4, and \S5.2]{Skalit}
over $V$ gives full exactness for every regular local homomorphism
$V\to R$. This applies whether or not $V$ is ramified.

Gabber rigidity \cite{Gabber} and Gillet's DVR theorem
\cite{Gillet} also imply generic
injectivity for henselian regular local rings with invertible
coefficients; a direct induction is proved in
\cite[Corollary~6.13]{FeldHenselian}.
In dimension two, this injectivity gives the full Gersten complex
by the two localization sequences \eqref{eq:coniveau-triangles}
and the DVR exact sequence of \cref{cor:point-in-dvr}.
The distinction between the henselian and general local cases
is illustrated by \cref{rem:henselization}.

The scope of \cref{thm:surface-gersten} includes nonhenselian
ramified surfaces outside the case of a regular local homomorphism
from a discrete valuation ring; \cref{rem:nonhenselian-cusp}
gives an explicit example. \Cref{thm:surface-gersten} allows arbitrary residue
fields and, in mixed characteristic $(0,p)$, arbitrary ramification
$p\in\mathfrak m^2$.
The invertibility of $N$ cannot be omitted in general, even for
complete regular local surfaces, by the counterexample
in \cite{FeldCounterexample}; see
\cref{rem:coefficient-hypothesis}.

For \'etale cohomology, Sakagaito proved the corresponding full
Gersten exact sequence over two-dimensional henselian regular local
rings for Tate twists of the sheaf of $N$-th roots of unity, with
$N$ invertible in the ring
\cite[p.~38, Theorem~9 of the published version]{Sakagaito}.

\subsection*{The proof}

The two principal constructions are
\cref{prop:cartier-vanishing,lem:residue-correction}.
Both choose a unit on an open subscheme whose restriction
to a specified closed subscheme is $1$. Its integral $K_1$-class
then acts by zero on the coherent theory of that closed subscheme,
by \eqref{eq:action-on-support}.
In \cref{prop:cartier-vanishing}, this is the complement of an
\'etale neighborhood inside a finite compactification.
In \cref{lem:residue-correction}, it is the intersection of
that open subscheme with a transverse curve carrying a
prescribed residue class.

\emph{Vanishing for Cartier divisors.}
Gabber's rigidity theorem for henselian pairs gives the \'etale
lifting of finite-coefficient classes in
\cref{lem:etale-coefficient-lift}; see \cite{Gabber} and
\cite[\href{https://arxiv.org/html/1803.10897v2\#S1.Thmdefinition4}{Theorem~1.4}]{CMM}.
For a noetherian semilocal ring $B$, a nonzerodivisor $g\in B$,
and a natural number $N\geq2$ invertible in $B$, this lifting
implies the vanishing of
\[
 K_q^{\mathrm{cn}}(B/gB;\Z/N)
 \xrightarrow{\operatorname{Cartan}}G_q(B/gB;\Z/N)
 \longrightarrow G_q(B;\Z/N)
 \qquad(q\in\mathbf N);
\]
this is \cref{prop:cartier-vanishing}.
The \'etale neighborhood is embedded in a finite $B$-scheme,
where a defining equation of the divisor is chosen equal to
$1$ on the complement of that neighborhood; see
\cref{lem:finite-compactification} and
\eqref{eq:normalized-generator}.
The corresponding integral $K_1$-class acts by zero on this
complement by \eqref{eq:action-on-support}; the module-boundary
formula \eqref{eq:module-boundary} and \cref{lem:cartier-boundary}
produce a class whose divisor boundary is the prescribed
Cartan image.
For regular $B$ and $B/gB$, \cref{prop:cartier-vanishing}
and localization \eqref{eq:coherent-localization} give the
short exact sequences of
\cref{cor:regular-divisor-localization} in every dimension.

\emph{Two transverse Cartier divisors.}
Let $(R,\mathfrak m,k)$ and $N$ satisfy
\cref{thm:surface-gersten}, let $D\subset\Spec R$ be a
reduced closed curve, and let $\Spec A\to D$ be its finite
normalization. Write the maximal ideals of $A$ as
$\mathfrak a_1,\ldots,\mathfrak a_s$ and their residue fields
as $L_i=A/\mathfrak a_i$.
For $m\in\mathbf N^*$ and $\theta\in G_m(D;\Z/N)$, let
$b_i\in K_{m-1}(L_i;\Z/N)$ be its image under the composite
\[
\begin{tikzcd}[column sep=large]
 G_m(D;\Z/N)\ar[r] &
 G_m(\Frac(A_{\mathfrak a_i});\Z/N)
   \ar[d,"\operatorname{Cartan}^{-1}"]\\
 K_{m-1}(L_i;\Z/N) &
 K_m(\Frac(A_{\mathfrak a_i});\Z/N)
   \ar[l,"\partial_{A_{\mathfrak a_i}}"]
\end{tikzcd}
\]
of generic restriction, inverse Cartan, and the DVR residue.
These classes satisfy
$\sum_i\Tr_{L_i/k}(b_i)=0$ by
\cref{lem:normalization-residues}.
Assume first that $|k|>s$.
\Cref{lem:parameter-normalization,lem:lift-residue-dvr}
give regular parameters $x,y$ of $R$ with
$xA=\mathfrak mA$ and finite free DVRs $H_i$ over $R/(x)$,
with uniformizer $y$ and residue field $L_i$.
\Cref{lem:joint-surface} places these rings on a finite
$R$-algebra $B$ with global nonzerodivisors $h,v$ and
compatible isomorphisms
\[
 B/hB\simeq A,\qquad B/vB\simeq\prod_iH_i,
 \qquad B/(h,v)\simeq\prod_iL_i.
\]
At $z_i=\ker(B\to L_i)$, the ring $B_{z_i}$ is regular
of dimension two with parameters $h,v$; this is the
transversality required in \cref{lem:residue-correction}.

\emph{Cancellation of one residue.}
By \cref{lem:coefficient-curve}, there are a DVR $B/e_iB$
and a class $b'_i\in K_{m-1}(B/e_iB;\Z/N)$ such that
$b'_i|_{L_i}=b_i$ and
$e_i\equiv h-v\pmod{z_i^2B_{z_i}}$.
By \cref{prop:cartier-vanishing} and the localization sequence
\eqref{eq:coherent-localization}, there is
$\gamma_i\in G_m(B[1/e_i];\Z/N)$ satisfying
\[
 \partial^B_{V(e_i)}\gamma_i=\operatorname{Cartan}(b'_i);
\]
this is the first step of \cref{lem:residue-correction}.
The images of $h$ and $v$ are uniformizers of $B/e_iB$,
so their quotient lifts to a unit $u_i\in B^\times$ by
\cref{lem:semilocal-facts}.
The key equality is
\[
 \left.\frac{h}{u_iv}\right|_{(B/e_iB)[1/(hv)]}=1.
\]
Consequently the $e_i$-boundary of
$[h/(u_iv)]\cdot\gamma_i|_{B[1/(e_ihv)]}$ is zero,
and this product extends to
$G_{m+1}(B[1/(hv)];\Z/N)$ by
\eqref{eq:module-boundary} and
\cref{lem:residue-correction}.
The valuations of $h/(u_iv)$ at the generic points of
$V(h)$ and $V(v)$ are $1$ and $-1$, respectively.
Together with \cref{lem:transverse-residues}, these
valuations give residue $b_i$ at $\mathfrak a_i$, zero
at the other $\mathfrak a_j$, and residue $-b_i$ on $H_i$;
finite pushforward to $R/(x)$ turns the last residue into
$-\Tr_{L_i/k}(b_i)$, as proved in
\cref{lem:residue-correction}.

\emph{From curves to the Gersten complex.}
Subtracting these localization boundaries from the image of
$\theta$ in $G_m(D\cup V(x);\Z/N)$ eliminates every
normalization residue; their residues on $R/(x)$ sum to
zero by \cref{eq:transfer-relation,eq:corrected-curve-class}.
The localization sequence \eqref{eq:coherent-localization},
applied to $A$ and $R/(x)$, then gives
\eqref{eq:remaining-curve-classes}, and each remaining
pushforward vanishes by
\cref{prop:cartier-vanishing,cor:point-in-dvr}.
In \cref{prop:curve-vanishing}, descent along a finite free
\'etale extension of degree prime to $N$ removes $|k|>s$,
while rank and connectivity treat the nonpositive degrees.
The localization sequence \eqref{eq:coherent-localization}
gives generic injectivity in
\cref{cor:generic-injectivity}.
Finally, the closed-point map into the connective
$K$-theory of finitely generated torsion $R$-modules factors
through $G(R/(x);\Z/N)$, as in
\eqref{eq:closed-point-factorization}, and vanishes on
homotopy groups by \cref{cor:point-in-dvr}.
\Cref{cor:generic-injectivity} and the two localization
sequences \eqref{eq:coniveau-triangles} give
\cref{eq:first-short-exact,eq:last-short-exact}; their
splice is the augmented Gersten complex
\eqref{eq:main-gersten}.

\section{Coefficients, localization, and residues}\label{sec:conventions}

All rings are commutative with identity. Schemes on which coherent
$G$-theory is used are noetherian. We use
$\mathbf N=\{0,1,2,\ldots\}$ and $\mathbf N^*=\mathbf N\setminus\{0\}$.
All degree indices are integers, and every coefficient order
$N$ is a natural number with $N\geq2$.
A discrete valuation ring is abbreviated to DVR.
A regular local surface means the spectrum of a regular local ring
of dimension two.
For a scheme $X$ and a point $x\in X$, $\mathcal O_X$ denotes
its structure sheaf and $\mathcal O_{X,x}$ its local ring at $x$.
For points $x,y\in X$, we say that $y$ is a specialization of
$x$, or that $x$ is a generalization of $y$, if
$y\in\overline{\{x\}}$.
On $X=\Spec B$, this means that the corresponding prime ideals
satisfy $\mathfrak p_x\subset\mathfrak p_y$.
For a prime $\mathfrak p$ of a ring $R$, $\kappa(\mathfrak p)$ denotes
the residue field of $R_{\mathfrak p}$.
For a ring, $K$- and $G$-theory notation refers to its affine spectrum.

\subsection{The two $K$-theories}

For a scheme $X$, let $K(X)$ denote the nonconnective
algebraic $K$-theory spectrum of perfect complexes, and let
$K^{\mathrm{cn}}(X)$ denote its connective cover. We use the
conventions of Thomason--Trobaugh \cite{TT}.
For a noetherian scheme $X$, let $G(X)$ denote connective Quillen $G$-theory of coherent
$\mathcal O_X$-modules. For $q\in\Z$, we write
$K_q(X)=\pi_qK(X)$, $K_q^{\mathrm{cn}}(X)=\pi_qK^{\mathrm{cn}}(X)$,
and $G_q(X)=\pi_qG(X)$.
For an exact category $\mathcal E$, the notation
$K^{\mathrm{cn}}(\mathcal E)$ denotes its connective Quillen
$K$-theory spectrum.
For a noetherian scheme $X$, the inclusion of perfect complexes
into bounded complexes with coherent cohomology induces the Cartan map
\[
 \operatorname{Cartan}:K^{\mathrm{cn}}(X)\longrightarrow G(X).
\]
For an affine scheme, it is induced by regarding a finite
projective module as a coherent module. The comparison with
bounded complexes is the Gillet--Waldhausen theorem
\cite[Theorem~1.11.7, \S\S3.12--3.13]{TT}.
If $T$ is a regular noetherian ring of finite dimension, the
resolution theorem and vanishing of negative $K$-groups give
natural equivalences
\begin{equation}\label{eq:regular-cartan}
 K(T)\xleftarrow{\ \sim\ }K^{\mathrm{cn}}(T)
      \xrightarrow[\operatorname{Cartan}]{\ \sim\ }G(T)
\end{equation}
by \cite[V.3.3]{Weibel} and \cite[Proposition~6.8(b)]{TT}.
We transport classes from $G(T)$ to $K(T)$ through the inverse
of the right-hand equivalence followed by the left-hand map.
The same convention applies after taking finite coefficients.
In particular, for a finite morphism $f:Y\to\Spec T$, the
pushforward with target $K_q(T;\Z/N)$ means the composite
\[
 G_q(Y;\Z/N)\xrightarrow{f_*}G_q(T;\Z/N)
 \xrightarrow{\operatorname{Cartan}^{-1}}
 K_q^{\mathrm{cn}}(T;\Z/N)
 \xrightarrow{\ \sim\ }K_q(T;\Z/N).
\]

Write $\mathbb S/N$ for the cofiber of multiplication by $N$ on
the sphere spectrum. We use the same cofiber convention for
$K^{\mathrm{cn}}(X;\Z/N)$ and $G(X;\Z/N)$, and smash the
Cartan map with $\mathbb S/N$ to obtain its finite-coefficient
version. We also use $\operatorname{Cartan}$ for the induced maps
on integral and finite-coefficient homotopy groups.
For a spectrum $E$, the cofiber sequence
for $E\wedge\mathbb S/N$ gives the natural short exact sequence
\begin{equation}\label{eq:coefficients}
0\longrightarrow \pi_q(E)/N
 \longrightarrow \pi_q(E\wedge\mathbb S/N)
 \longrightarrow \pi_{q-1}(E)[N]\longrightarrow0.
\end{equation}
Here $\pi_{q-1}(E)[N]$ is the kernel of multiplication by $N$.
In particular, an integer relatively prime to $N$ acts invertibly
on every group $\pi_q(E\wedge\mathbb S/N)$: it acts invertibly on
both outer terms of \eqref{eq:coefficients}, and hence on the middle
term. We will use this observation for descent along a finite free
extension.

A ring homomorphism $A\to B$ induces
$K^{\mathrm{cn}}(A)\to K^{\mathrm{cn}}(B)$ by derived extension of
scalars. This is pullback along $\Spec B\to\Spec A$.
For $c\in K_q^{\mathrm{cn}}(A;\Z/N)$, its image is denoted $c|_B$;
when $B=A/I$, it is the reduction of $c$ modulo $I$.
We use the same restriction notation for scheme pullbacks.
Derived pullback on $G$-theory is used for morphisms of finite Tor
dimension, so that bounded complexes with coherent cohomology
remain bounded. The connecting homomorphisms in localization
lower the degree by one.

Since $G(X)$ is connective, $G_q(X;\Z/N)=0$ for $q<0$.
For a regular local ring $R$, its projective modules are free and
its negative $K$-groups vanish. Consequently
$K_0(R;\Z/N)=\Z/N$ by rank and $K_q(R;\Z/N)=0$ for $q<0$.

\subsection{Localization and its operations}

For a closed subscheme $Z\subset X$ with open complement $U$,
coherent localization and d\'evissage give a cofiber sequence
\begin{equation}\label{eq:coherent-localization}
G(Z)\longrightarrow G(X)\longrightarrow G(U)
 \xrightarrow{\partial^X_Z}\Sigma G(Z).
\end{equation}
We use the same decoration $\partial^X_Z$ for its connecting
homomorphisms for $q\in\Z$, before and after taking finite coefficients:
\[
 \partial^X_Z:G_q(X\setminus Z;\Z/N)
       \longrightarrow G_{q-1}(Z;\Z/N).
\]
For an affine ambient scheme $\Spec B$, the upper decoration
is its coordinate ring $B$; thus $\partial^B_{V(I)}$ denotes
the boundary for the closed subscheme $V(I)\subset\Spec B$.
The lower decoration always specifies the closed subscheme or
closed support in that ambient scheme. The $G$-theory with support
depends only on the underlying closed set; thus $Z$ may be replaced
by its reduction.
The localization sequence is functorial at the level of spectra
\cite[V.4.1, V.6.11]{Weibel}.
Smashing \eqref{eq:coherent-localization} with $\mathbb S/N$ gives
the finite-coefficient sequence used throughout the proof.

We use Quillen's connecting homomorphisms with the index
convention of \cite[V, Exercise~5.1 and Example~6.1.2]{Weibel}.
If an endomorphism $f:M\to M$ of a coherent module becomes an
automorphism on $U$, then
\[
 \partial^X_Z[f|_U]=[\operatorname{coker}f]-[\ker f]
\]
in the Grothendieck group of coherent modules supported on $Z$,
identified with $G_0(Z)$ by d\'evissage.
For computations with complexes, this is the class of the
two-term complex \mbox{$[M\xrightarrow{f}M]$}, with its target in
cohomological degree zero. We use the natural
Gillet--Waldhausen comparison with this Quillen construction
\cite[Theorem~1.11.7, \S3.13]{TT}.

A finite morphism $f:Y\to X$ gives a pushforward on $G$-theory
by the exact restriction-of-scalars functor on coherent modules.
It commutes with localization when the closed support in $Y$ is
the inverse image of the support in $X$. For a finite field
extension $L/k$, the resulting map is denoted
\[
 \Tr_{L/k}:K_q(L;\Z/N)\longrightarrow K_q(k;\Z/N).
\]
For nested closed supports, inclusion of the coherent support
categories gives a map of localization sequences. We will use
this as well as finite pushforward.

Tensor product with a perfect complex defines the integral action
$K^{\mathrm{cn}}(X)\wedge G(X)\to G(X)$ and makes localization
a sequence of $K^{\mathrm{cn}}(X)$-modules
\cite[IV.6.6, V.3.12, V.6.11]{Weibel}.
For the closed immersion $i:Z\hookrightarrow X$, a perfect
complex $P^\bullet$ on $X$, and a bounded complex
$M^\bullet$ of coherent $\mathcal O_Z$-modules, the projection
formula is the natural equivalence
\begin{equation}\label{eq:action-on-support}
 P^\bullet\otimes_{\mathcal O_X}^{\mathbf L}i_*M^\bullet
 \simeq i_*\bigl(Li^*P^\bullet
              \otimes_{\mathcal O_Z}^{\mathbf L}M^\bullet\bigr).
\end{equation}
Here $i_*$ is exact, and $Li^*P^\bullet$ is perfect on $Z$;
see \cite[\stackstag{0B54}, \stackstag{0B55}, \stackstag{09UA}]{Stacks}.
Under d\'evissage, this equivalence identifies the action on
the supported term with the composite
\[
 K^{\mathrm{cn}}(X)\wedge G(Z)
 \xrightarrow{\ i^*\wedge1\ }
 K^{\mathrm{cn}}(Z)\wedge G(Z)\longrightarrow G(Z).
\]
Thus a perfect-complex class acts on $G(Z)$ through its
restriction to $Z$.
Smashing the integral action with $\mathbb S/N$ gives both pairings
\[
 \begin{aligned}
 K^{\mathrm{cn}}(X)\wedge G(X;\Z/N)&\longrightarrow G(X;\Z/N),\\
 K^{\mathrm{cn}}(X;\Z/N)\wedge G(X)&\longrightarrow G(X;\Z/N).
 \end{aligned}
\]
For $r,q\in\Z$, take
\[
 (\alpha,\beta)\in
 K_r^{\mathrm{cn}}(X)\times G_q(U;\Z/N)
 \quad\text{or}\quad
 K_r^{\mathrm{cn}}(X;\Z/N)\times G_q(U),
\]
respectively.
Tensor product with a perfect complex on the right commutes
with the connecting morphism:
$\partial^X_Z(\beta\cdot\alpha|_U)
=(\partial^X_Z\beta)\cdot\alpha|_Z$;
this is the localization pairing of
\cite[V, Exercise~5.3]{Weibel}.
The identity is natural at the level of spectra, so it also
holds when either one of the two inputs carries $\Z/N$
coefficients, with the other input integral.
Moving the degree-$r$ perfect class to the left gives
\begin{equation}\label{eq:module-boundary}
\begin{aligned}
 \partial^X_Z(\alpha|_U\cdot\beta)
  &=(-1)^{rq}(\partial^X_Z\beta)\cdot\alpha|_Z\\
  &=(-1)^{rq+r(q-1)}\alpha|_Z\cdot\partial^X_Z\beta\\
  &=(-1)^r\alpha|_Z\cdot\partial^X_Z\beta
     \quad\text{in }G_{r+q-1}(Z;\Z/N).
\end{aligned}
\end{equation}
For a unit $a\in\Gamma(X,\mathcal O_X)^\times$, multiplication
by $[a]\in K_1(X)$ uses its integral $K$-class.

\begin{lemma}\label{lem:cartier-boundary}
Let $B$ be a noetherian ring, let $g\in B$ be a nonzerodivisor,
and let $N\geq2$ be a natural number.
For every $q\in\mathbf N$ and
$c\in K_q^{\mathrm{cn}}(B;\Z/N)$, the localization boundary
\[
 \partial^B_{V(g)}:G_{q+1}(B[1/g];\Z/N)
 \longrightarrow G_q(B/gB;\Z/N)
\]
satisfies
\[
 \partial^B_{V(g)}\bigl([g]\cdot
 \operatorname{Cartan}(c|_{B[1/g]})\bigr)
 =\operatorname{Cartan}(c|_{B/gB}).
\]
\end{lemma}

\begin{proof}
Apply the index convention to multiplication by $g$ on $B$.
Its kernel is zero and its cokernel is $B/gB$, so
\[
 \partial^B_{V(g)}\operatorname{Cartan}([g])
   =[B/gB]\quad\text{in }G_0(B/gB).
\]
Equivalently, the supported two-term complex
$[B\xrightarrow{g}B]$, with target in degree zero, is
quasi-isomorphic to $B/gB$ in degree zero. This is the
arbitrary-ring calculation in
\cite[V, Example~6.1.2]{Weibel}.
Graded commutativity of the perfect-complex product, its
compatibility with the Cartan map, and
\eqref{eq:module-boundary} give
\[
\begin{aligned}
 \partial^B_{V(g)}\bigl([g]\cdot
       \operatorname{Cartan}(c|_{B[1/g]})\bigr)
 &=(-1)^q\partial^B_{V(g)}\bigl(c|_{B[1/g]}\cdot
       \operatorname{Cartan}([g])\bigr)\\
 &=(-1)^{2q}c|_{B/gB}\cdot[B/gB]\\
 &=\operatorname{Cartan}(c|_{B/gB}).
\end{aligned}
\]
The last equality is the definition of the Cartan map through
tensor product with the structure module.
\end{proof}

For a discrete valuation ring $V$ with residue field $l$, we use
the single lower decoration $\partial_V$ for its $K$-theory residue.
For every $r\in\Z$, it is the homomorphism
\[
\begin{aligned}
 \partial_V &:K_r(\Frac V;\Z/N)\longrightarrow K_{r-1}(l;\Z/N),\\
 \partial_V &=\operatorname{Cartan}^{-1}
       \circ\partial^V_{\Spec l}\circ\operatorname{Cartan}.
\end{aligned}
\]
The Cartan maps use \eqref{eq:regular-cartan} for the two fields.
The same notation and formula apply to integral groups.
For $q\in\Z$, $a\in\Frac(V)^\times$, and
$\alpha\in K_q(V;\Z/N)$, \Cref{lem:cartier-boundary} gives
\begin{equation}\label{eq:unit-residue}
 \partial_V\bigl([a]\cdot\alpha|_{\Frac(V)}\bigr)
 =\operatorname{ord}_V(a)\,\alpha|_l.
\end{equation}
Here $\operatorname{ord}_V:\Frac(V)^\times\to\mathbf Z$ is the
valuation normalized by $\operatorname{ord}_V(\pi)=1$ for a
generator $\pi$ of the maximal ideal of $V$.
For $q<0$, both sides vanish by connectivity.
For $q\in\mathbf N$, choose a uniformizer $\pi$ and let
$u=a\pi^{-\operatorname{ord}_V(a)}\in V^\times$.
Then $[a]=\operatorname{ord}_V(a)[\pi]+[u]$ in $K_1(\Frac(V))$.
\Cref{lem:cartier-boundary} computes the first summand, and the second is the
restriction of $[u]\cdot\alpha\in K_{q+1}(V;\Z/N)$, whose
boundary is zero by exactness of \eqref{eq:coherent-localization}.

\subsection{Transverse restrictions}

We record the compatibility of localization with Tor-independent
pullback to a transverse divisor. The proof constructs the map
of localization sequences and identifies its supported term;
the latter identification is the $G$-theoretic base-change
formula of \cite[V.3.7.2]{Weibel}.

\begin{lemma}\label{lem:transverse-residues}
Let $(B,\mathfrak n,L)$ be a regular local ring of dimension two,
let $h,e$ be a regular system of parameters, and let $N\geq2$
be a natural number. For $m\in\Z$ and
$\gamma\in G_m(B[1/e];\Z/N)$, one has
\[
 \partial_{B/hB}\bigl(\operatorname{Cartan}^{-1}
       (\gamma|_{\Frac(B/hB)})\bigr)
   =\operatorname{Cartan}^{-1}\bigl((\partial^B_{V(e)}\gamma)|_L\bigr)
   \quad\text{in }K_{m-1}(L;\Z/N).
\]
Here
$\partial^B_{V(e)}:G_m(B[1/e];\Z/N)\to G_{m-1}(B/eB;\Z/N)$
is the coherent localization boundary, whereas
$\partial_{B/hB}:K_m(\Frac(B/hB);\Z/N)\to K_{m-1}(L;\Z/N)$
is the $K$-theory residue of the DVR $B/hB$.
The restrictions inside the parentheses are derived pullbacks
in $G$-theory. Each inverse Cartan map is followed by the
connective-cover equivalence in \eqref{eq:regular-cartan},
for $\Frac(B/hB)$ on the left and $L$ on the right.
\end{lemma}

\begin{proof}
The rings $B$, $B/hB$, $B/eB$, their indicated localizations,
and $L$ are regular of finite dimension, so the comparisons
\eqref{eq:regular-cartan} are equivalences.
We first construct a diagram in integral $G$-theory from the
Cartesian square
\[
\begin{tikzcd}
 \Spec L\ar[r]\ar[d] & \Spec(B/eB)\ar[d]\\
 \Spec(B/hB)\ar[r] & \Spec B
\end{tikzcd}
\]
using bounded complexes.
For the regular ring $B$, every bounded complex of finite
modules is represented by a bounded complex of finite
projective modules. We use these complexes, with degreewise
split monomorphisms as cofibrations and quasi-isomorphisms
as weak equivalences, to compute $G(B)$ by the resolution
theorem \cite[V.3.3]{Weibel} and the Gillet--Waldhausen
theorem \cite[Theorem~1.11.7]{TT}. The same model computes
$G(B/hB)$ over $B/hB$.
Termwise tensor product with $B/hB$ preserves these
cofibrations and quasi-isomorphisms: the cone of a
quasi-isomorphism between bounded projective complexes is
bounded acyclic projective, hence contractible.
For a bounded projective complex $P^\bullet$, there is a
natural identification
\[
 (P^\bullet\otimes_B B/hB)[1/e]
   \simeq P^\bullet[1/e]\otimes_{B[1/e]}(B/hB)[1/e].
\]
Consequently tensor product sends a complex acyclic after
inverting $e$ to one with the same property, and sends a map
which is a quasi-isomorphism after inverting $e$ to such a
map. It therefore induces a map of Waldhausen localization
sequences. The comparison with coherent localization and its supported
terms is given by \cite[Lemma~3.12 and Corollary~3.13]{TT}
and \cite[V.6.1]{Weibel}.

We identify the map on the closed terms. The sequence
\[
 0\longrightarrow B\xrightarrow{h}B
   \longrightarrow B/hB\longrightarrow0
\]
is a free resolution. Tensoring it with $B/eB$ gives
$[B/eB\xrightarrow{h}B/eB]$.
Since the image of $h$ is a uniformizer of the DVR $B/eB$,
this complex has cohomology $L$ in degree zero and zero in
every other degree. Thus
\[
 (B/eB)\otimes_B^{\mathbf L}B/hB\simeq L.
\]
In particular, the square is Tor-independent. Its horizontal
arrows have finite Tor dimension, as the displayed two-term
resolutions show; see also
\cite[\stackstag{068C}]{Stacks}.
For every bounded complex $M^\bullet$ of finite $B/eB$-modules,
associativity of derived tensor product gives the natural
identifications
\[
\begin{aligned}
 M^\bullet\otimes_B^{\mathbf L}B/hB
 &\simeq
 M^\bullet\otimes_{B/eB}^{\mathbf L}
       \bigl((B/eB)\otimes_B^{\mathbf L}B/hB\bigr)\\
 &\simeq M^\bullet\otimes_{B/eB}^{\mathbf L}L.
\end{aligned}
\]
These identifications are compatible with regarding a
$B/eB$-module as a coherent $B$-module supported on $V(e)$.
Under d\'evissage, the induced map on the supported terms is
therefore derived restriction $G(B/eB)\to G(L)$.

Since the image of $e$ is a uniformizer of $B/hB$, one has
$(B/hB)[1/e]=\Frac(B/hB)$. The resulting diagram is
\[
\begin{tikzcd}[column sep=large]
 G(B/eB)\ar[r]\ar[d] & G(B)\ar[r]\ar[d]
   & G(B[1/e])\ar[d]\\
 G(L)\ar[r] & G(B/hB)\ar[r]
   & G(\Frac(B/hB)).
\end{tikzcd}
\]
Its rows are instances of the coherent localization sequence
\eqref{eq:coherent-localization}.
Smashing with $\mathbb S/N$ and taking connecting homomorphisms
gives the equality of the two derived restrictions in
$G_{m-1}(L;\Z/N)$.
The Cartan equivalences for $B/hB$, $\Frac(B/hB)$, and $L$
identify the lower boundary with the $K$-theory residue
$\partial_{B/hB}$.
Applying their inverses gives precisely the formula in the statement.
\end{proof}

\section{Vanishing for Cartier divisors}\label{sec:cartier}

\begin{proposition}\label{prop:cartier-vanishing}
Let $B$ be a noetherian semilocal ring, let $g\in B$ be a
nonzerodivisor, and let $N\geq2$ be invertible in $B$.
For every $q\in\mathbf N$, the composite
\[
 K_q^{\mathrm{cn}}(B/gB;\Z/N)
 \longrightarrow G_q(B/gB;\Z/N)
 \longrightarrow G_q(B;\Z/N)
\]
is zero.
If $B/gB$ is regular, the map
$G_q(B/gB;\Z/N)\to G_q(B;\Z/N)$ is zero for every $q\in\Z$.
\end{proposition}

\subsection{Semilocal algebra and lifting coefficients}

We first record the algebraic facts used to prove
\cref{prop:cartier-vanishing}.

\begin{lemma}\label{lem:semilocal-facts}
Let $B$ be a semilocal ring.
\begin{enumerate}
\item For every ideal $I\subset B$, the homomorphism
$B^\times\to(B/I)^\times$ is surjective.
\item Every invertible $B$-module is free of rank one.
In particular, every invertible ideal of $B$ is generated
by a nonzerodivisor.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, choose a lift $a\in B$ of the prescribed unit.
For every maximal ideal $\mathfrak n$ containing $I$, one has
$a\notin\mathfrak n$. The ideal $I$ and the finitely many maximal
ideals not containing $I$ are pairwise comaximal.
The Chinese remainder theorem \cite[\stackstag{00DT}]{Stacks}
gives $b\in I$ such that
$b\equiv1-a\pmod{\mathfrak n}$ at each of those maximal ideals.
Then $a+b$ lifts the prescribed unit and lies in no maximal ideal
of $B$, so $a+b\in B^\times$.

For \textup{(ii)}, let $P$ be an invertible $B$-module.
For each maximal ideal $\mathfrak n$, choose a basis of the
one-dimensional $B/\mathfrak n$-vector space $P/\mathfrak nP$.
Tensoring the Chinese-remainder isomorphism
\cite[\stackstag{00DT}]{Stacks} with $P$ shows that
$P\to\prod_{\mathfrak n}P/\mathfrak nP$ is surjective,
where the product runs over the maximal ideals of $B$.
Choose $p\in P$ having the prescribed images.
The homomorphism $B\to P$, $b\mapsto bp$, becomes an
isomorphism at every maximal ideal: $P_{\mathfrak n}$ is free
of rank one, and the coordinate of $p$ in a basis is a unit.
Its kernel and cokernel therefore vanish, so $B\simeq P$;
see also \cite[\stackstag{02M9}]{Stacks}.
If $P$ is an ideal, the composite $B\simeq P\hookrightarrow B$
is multiplication by $p$ and is injective. Thus $p$ is a
nonzerodivisor.
\end{proof}

\begin{lemma}[Finite compactification]\label{lem:finite-compactification}
Let $B$ be a ring and let $C$ be a quasi-finite
$B$-algebra of finite type. There are a finite $B$-algebra $B'$
and an open immersion
$j:\Spec C\hookrightarrow\Spec B'$ over $\Spec B$.
Let $A$ be a finite $B$-algebra equipped with a surjective
$B$-algebra homomorphism $C\to A$.
Then the composite $B'\to C\to A$ is surjective.
If $\ker(C\to A)$ is an invertible $C$-module, then
$\ker(B'\to A)$ is an invertible $B'$-module.
\end{lemma}

\begin{proof}
The open immersion $j$ is the affine form of Zariski's main
theorem \cite[\stackstag{00QB}]{Stacks}.
The composite
\[
 \Spec A\hookrightarrow\Spec C\xrightarrow{j}\Spec B'
\]
is an immersion. A finite set of $B$-module generators of $A$
also generates $A$ over $B'$, because the $B$-action factors
through $B'$. Hence $\Spec A\to\Spec B'$ is finite, and its
image is closed \cite[\stackstag{01WM}]{Stacks}.
An immersion with closed image is a closed immersion
\cite[\stackstag{01IQ}]{Stacks}; equivalently, $B'\to A$
is surjective.

Let $J=\ker(B'\to A)$.
Since $\Spec A\to\Spec B'$ factors through the open
$\Spec C$, the canonical map $A\otimes_{B'}C\to A$
is an isomorphism.
The $B'$-algebra $C$ is flat, so tensoring
$0\to J\to B'\to A\to0$ with $C$ gives
\[
 0\longrightarrow J\otimes_{B'}C
 \longrightarrow C\longrightarrow A\longrightarrow0.
\]
Consequently $JC=\ker(C\to A)$.
The two opens $\Spec C$ and $\Spec B'\setminus\Spec A$
cover $\Spec B'$. On this cover the ideal sheaf of
$\Spec A\hookrightarrow\Spec B'$ satisfies
\[
 \widetilde J|_{\Spec C}=\widetilde{\ker(C\to A)},
 \qquad
 \widetilde J|_{\Spec B'\setminus\Spec A}
   =\mathcal O_{\Spec B'\setminus\Spec A}.
\]
Both restrictions are invertible when $\ker(C\to A)$ is
invertible. Thus $\widetilde J$ is invertible, as asserted.
\end{proof}

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:etale-coefficient-lift}
Let $B$ be a commutative ring, let $I\subset B$ be an ideal,
and let $N\geq2$ be invertible in $B$.
For every $q\in\mathbf N$ and every
$c\in K_q^{\mathrm{cn}}(B/I;\Z/N)$, there are an \'etale
$B$-algebra $C$ and a class
$c'\in K_q^{\mathrm{cn}}(C;\Z/N)$ such that
the canonical map $B/I\to C/IC$ is an isomorphism and $c'$
maps to $c$ under
\[
 K_q^{\mathrm{cn}}(C;\Z/N)
 \longrightarrow K_q^{\mathrm{cn}}(C/IC;\Z/N)
 \xrightarrow{\ \sim\ }K_q^{\mathrm{cn}}(B/I;\Z/N).
\]
The last arrow is induced by the inverse of the canonical
isomorphism $B/I\to C/IC$.
\end{lemma}

\begin{proof}
Let $(B^h,IB^h)$ be the henselization of the pair $(B,I)$.
The canonical map $B/I\to B^h/IB^h$ is an isomorphism, and
$B^h$ is the filtered colimit of \'etale $B$-algebras $C$ for
which $B/I\to C/IC$ is an isomorphism; see the proof of
\cite[\stackstag{0A02}]{Stacks}.
Gabber's rigidity theorem gives an equivalence
\[
 K^{\mathrm{cn}}(B^h;\Z/N)
   \xrightarrow{\ \sim\ }K^{\mathrm{cn}}(B/I;\Z/N)
\]
by \cite[\href{https://arxiv.org/html/1803.10897v2\#S1.Thmdefinition4}{Theorem~1.4}]{CMM}; see also \cite{Gabber}.
Connective $K$-theory commutes with filtered colimits
\cite[IV.6.4]{Weibel}, as do smashing with $\mathbb S/N$
and homotopy groups. Consequently
\[
 \varinjlim_C K_q^{\mathrm{cn}}(C;\Z/N)
   \xrightarrow{\ \sim\ } K_q^{\mathrm{cn}}(B/I;\Z/N).
\]
Represent $c$ at one stage of this filtered colimit.
That stage and its representative give $C$ and $c'$.
\end{proof}

\subsection{Proof and localization consequences}

\begin{proof}[Proof of \Cref{prop:cartier-vanishing}]
The case $B/gB=0$ is immediate, so assume that the divisor
$D=\Spec(B/gB)$ is nonempty, and write
$i:D\hookrightarrow\Spec B$ for its closed immersion. Fix
$c\in K_q^{\mathrm{cn}}(B/gB;\Z/N)$.

Apply \Cref{lem:etale-coefficient-lift} with $I=gB$.
It gives an \'etale $B$-algebra $C$ with canonical isomorphism
$B/gB\xrightarrow{\sim}C/gC$ and a class
$c'\in K_q^{\mathrm{cn}}(C;\Z/N)$ whose reduction corresponds to $c$.

\smallskip
\noindent\emph{A finite compactification.}
The \'etale $B$-algebra $C$ is of finite type and quasi-finite
\cite[\stackstag{00U5}]{Stacks}.
By \Cref{lem:finite-compactification}, there are a finite
$B$-algebra $B'$ and an open immersion
$\Spec C\hookrightarrow\Spec B'$ over $\Spec B$.
Let $f:\Spec B'\to\Spec B$ be the finite structure morphism.
The composite
$B\to B'\to C\to C/gC\xrightarrow{\sim}B/gB$
is the quotient homomorphism; the last arrow is the inverse
of the canonical isomorphism $B/gB\to C/gC$.
Hence $B'\to B/gB$ is surjective. It defines a closed immersion
$i':D\hookrightarrow\Spec B'$ with $f\circ i'=i$.
Let
\[
 J=\ker(B'\longrightarrow B/gB).
\]
On $\Spec C$, the ideal sheaf $\widetilde J$ is the sheaf
associated to $JC=gC$. Flatness of $C$ over $B$ preserves
the exact sequence defining $B/gB$, giving
\[
 0\longrightarrow C\xrightarrow{g}C
 \longrightarrow C/gC\longrightarrow0.
\]
Thus $gC$ is free of rank one as a $C$-module; this is the
flat-pullback criterion for an effective Cartier divisor
\cite[\stackstag{02OO}]{Stacks}.
Applying the last assertion of \Cref{lem:finite-compactification}
to the finite $B$-algebra $B/gB$ shows that $J$ is invertible.
The ring $B'$ is semilocal because it is finite over $B$.
By \Cref{lem:semilocal-facts}\textup{(ii)}, choose a
nonzerodivisor $t\in B'$ with $J=tB'$.

Let $Z=V(I_Z)$ be the reduced closed complement of $\Spec C$
in $\Spec B'$, where $I_Z\subset B'$ is its radical ideal.
Since $Z\cap D=\varnothing$, one has $J+I_Z=B'$ and hence
$t\bmod I_Z\in(B'/I_Z)^\times$.
By \Cref{lem:semilocal-facts}\textup{(i)}, choose
$u\in(B')^\times$ with
$u\bmod I_Z=(t\bmod I_Z)^{-1}$.
Replacing $t$ by $ut$ preserves $J=tB'$ and gives
\begin{equation}\label{eq:normalized-generator}
 t\bmod I_Z=1\quad\text{in }B'/I_Z.
\end{equation}

\smallskip
\noindent\emph{Extending a product across the closed complement.}
The closed subscheme $Z$ lies in $\Spec B'[1/t]$, with open
complement $\Spec C[1/t]$.
The integral class $[t]\in K_1(B'[1/t])$ acts on the
localization sequence for this closed immersion.
Equations \eqref{eq:action-on-support}, \eqref{eq:module-boundary},
and \eqref{eq:normalized-generator} give
\[
 \begin{aligned}
 \partial^{B'[1/t]}_Z\bigl([t]\cdot
       \operatorname{Cartan}(c'|_{C[1/t]})\bigr)
 &=-[t\bmod I_Z]\cdot
       \partial^{B'[1/t]}_Z\operatorname{Cartan}(c'|_{C[1/t]})\\
 &=-[1]\cdot
       \partial^{B'[1/t]}_Z\operatorname{Cartan}(c'|_{C[1/t]})=0,
 \end{aligned}
\]
since $[1]=0$ in $K_1(Z)$.
Exactness of \eqref{eq:coherent-localization} supplies
\[
 \delta\in G_{q+1}(B'[1/t];\Z/N),
 \qquad
 \delta|_{C[1/t]}
   =[t]\cdot\operatorname{Cartan}(c'|_{C[1/t]}).
\]

\smallskip
\noindent\emph{Computing its boundary at the divisor.}
The open subscheme $\Spec C\subset\Spec B'$ contains all of $D$.
Denote the connecting homomorphisms for
$D\hookrightarrow\Spec B'$ and $D\hookrightarrow\Spec C$
by $\partial^{B'}_D$ and $\partial^C_D$, respectively.
Restriction along $\Spec C\hookrightarrow\Spec B'$ gives
the commutative diagram
\[
\begin{tikzcd}[column sep=large]
G_{q+1}(B'[1/t];\Z/N)\ar[r,"\partial^{B'}_D"]\ar[d]
 &G_q(D;\Z/N)\ar[r,"i'_*"]\ar[d,equal]
 &G_q(B';\Z/N)\ar[d]\\
G_{q+1}(C[1/t];\Z/N)\ar[r,"\partial^C_D"]
 &G_q(D;\Z/N)\ar[r]
 &G_q(C;\Z/N),
\end{tikzcd}
\]
whose rows are segments of \eqref{eq:coherent-localization}.
The outer vertical arrows are restriction, and the central
vertical arrow is the identity.
The image of $t$ in $C$ generates $JC=gC$.
Applying \Cref{lem:cartier-boundary} to $C$, $t$, and $c'$ gives
\[
 \partial^{B'}_D\delta
 =\partial^C_D\bigl([t]\cdot
       \operatorname{Cartan}(c'|_{C[1/t]})\bigr)
 =\operatorname{Cartan}(c)
 \quad\text{in }G_q(D;\Z/N).
\]
Here $C/tC=C/gC$ is identified with $B/gB$ by the canonical
isomorphism used to lift $c$.
Functoriality of finite pushforward and $f\circ i'=i$ give
\[
\begin{tikzcd}[column sep=large]
G_q(D;\Z/N)\ar[r,"i'_*"]\ar[d,equal]
 &G_q(B';\Z/N)\ar[d,"f_*"]\\
G_q(D;\Z/N)\ar[r,"i_*"]
 &G_q(B;\Z/N).
\end{tikzcd}
\]
Consequently, exactness of the top localization sequence yields
\[
 i_*\operatorname{Cartan}(c)
 =f_*i'_*\operatorname{Cartan}(c)
 =f_*i'_*\partial^{B'}_D\delta=0.
\]

If $B/gB$ is regular, its connective perfect $K$-theory agrees
with coherent $G$-theory in nonnegative degrees. Every class of
$G_q(B/gB;\Z/N)$ is therefore covered by the argument for $q\in\mathbf N$.
For $q<0$ this group is zero by connectivity.
\end{proof}

\begin{corollary}\label{cor:regular-divisor-localization}
Let $B$ be a noetherian regular semilocal ring, let $g\in B$
be a nonzerodivisor such that $B/gB$ is regular, and let
$N\geq2$ be a natural number invertible in $B$.
For every $q\in\Z$, localization \eqref{eq:coherent-localization}
gives a short exact sequence
\[
 0\longrightarrow K_q(B;\Z/N)
 \longrightarrow K_q(B[1/g];\Z/N)
 \longrightarrow K_{q-1}(B/gB;\Z/N)
 \longrightarrow0.
\]
\end{corollary}

\begin{proof}
The noetherian regular semilocal ring $B$ has finite dimension:
its dimension is the maximum of the dimensions of its finitely
many regular local rings at maximal ideals.
Thus $B$, $B/gB$, and $B[1/g]$ are regular of finite dimension,
so their coherent $G$-theories agree with their $K$-theories.
By \Cref{prop:cartier-vanishing}, the pushforwards
\[
 K_j(B/gB;\Z/N)\longrightarrow K_j(B;\Z/N)
\]
are zero for $j=q$ and $j=q-1$.
The long exact sequence of \eqref{eq:coherent-localization}
for $\Spec(B/gB)\subset\Spec B$ gives the assertion.
\end{proof}

For discrete valuation rings, the following recovers Gillet's
theorem \cite{Gillet}.

\begin{corollary}\label{cor:point-in-dvr}
Let $V$ be a noetherian discrete valuation ring with residue
field $l$, and let $N\geq2$ be invertible in $V$. Then
$K_q(l;\Z/N)\to K_q(V;\Z/N)$ is zero for every $q\in\Z$.
Consequently the localization sequence \eqref{eq:coherent-localization} gives
\[
0\longrightarrow K_q(V;\Z/N)
\longrightarrow K_q(\Frac V;\Z/N)
\longrightarrow K_{q-1}(l;\Z/N)\longrightarrow0
\]
for every $q\in\Z$.
\end{corollary}

\begin{proof}
Apply \Cref{prop:cartier-vanishing} to a uniformizer of $V$.
The residue field and $V$ are regular, so their $G$-theories
agree with their $K$-theories.
The short exact sequences are also the DVR case of
\Cref{cor:regular-divisor-localization}.
\end{proof}

\section{Finite schemes and transverse curves}\label{sec:geometry}

The construction of \cref{lem:residue-correction} requires
both a finite scheme containing two transverse Cartier
divisors and a third divisor carrying a prescribed
finite-coefficient class. The first construction is
completed in \cref{lem:joint-surface}; the second, in
\cref{lem:coefficient-curve}. We give the algebraic
preparations and geometric constructions in that order.

\subsection{Parameters and auxiliary discrete valuation rings}

\begin{lemma}\label{lem:parameter-normalization}
Let $(R,\mathfrak m,k)$ be a regular local ring of dimension two,
and let $A$ be a finite regular $R$-algebra with $s$ maximal
ideals, whose maximal local rings all have dimension one.
If $|k|>s$, there is a regular system of parameters $x,y$ of
$R$ such that $xA=\mathfrak mA$. Moreover, $x$ is a
nonzerodivisor on $A$.
\end{lemma}

\begin{proof}
Choose regular parameters $a,b$ of $R$. For each maximal ideal
$\mathfrak a_i$ of $A$, the ring $A_{\mathfrak a_i}$ is a DVR;
write $L_i=A/\mathfrak a_i$, and choose a uniformizer
$\pi_i$ and its normalized valuation $w_i$, with
$w_i(0)=+\infty$.
For an element of $R$, its $w_i$-value means the value of its
image under $R\to A_{\mathfrak a_i}$.
Since $A$ is finite over $R$, every $\mathfrak a_i$ lies over
$\mathfrak m$. The algebra $A/\mathfrak mA$ is finite-dimensional
over $k$, hence Artinian \cite[\stackstag{00J6}]{Stacks}.
Its localization
\[
 A_{\mathfrak a_i}/\mathfrak mA_{\mathfrak a_i}
   \simeq (A/\mathfrak mA)_{\mathfrak a_i}
\]
is a local Artinian ring \cite[\stackstag{00JB}]{Stacks}.
Its maximal ideal is nilpotent \cite[\stackstag{00J8}]{Stacks};
therefore every nonunit, and in particular every zero divisor,
is nilpotent. This says that $\mathfrak mA_{\mathfrak a_i}$
is $\mathfrak a_iA_{\mathfrak a_i}$-primary.
The ideal $\mathfrak mA_{\mathfrak a_i}$ is nonzero: if it
were zero, the displayed local Artinian quotient would be
$A_{\mathfrak a_i}$ itself, contradicting its dimension one.
Since $\mathfrak m=(a,b)$, at least one of the images of $a,b$
in $A_{\mathfrak a_i}$ is therefore nonzero. Both images lie
in $\mathfrak a_iA_{\mathfrak a_i}=\pi_iA_{\mathfrak a_i}$.
A nonzero element of $\pi_iA_{\mathfrak a_i}$ has
positive integral valuation, while the zero element has
valuation $+\infty$. Hence
\[
 d_i=\min\{w_i(a),w_i(b)\}\in\mathbf N^*,
 \qquad
 \mathfrak mA_{\mathfrak a_i}
   =(a,b)A_{\mathfrak a_i}
   =\pi_i^{d_i}A_{\mathfrak a_i}.
\]
For the ideal equality, both generators are divisible by
$\pi_i^{d_i}$, and at least one is a unit times
$\pi_i^{d_i}$; see \cite[\stackstag{00PD}]{Stacks}.

The local homomorphism $R\to A_{\mathfrak a_i}$ induces the
field embedding $k\hookrightarrow L_i$.
Let $\bar\lambda\in k$ and let $\lambda,\lambda'\in R$ be
two lifts. Since $\lambda-\lambda'\in\mathfrak m$ and
$b\in\mathfrak m$, one has
\[
 (\lambda-\lambda')b\in
 \mathfrak m^2A_{\mathfrak a_i}
   =\pi_i^{2d_i}A_{\mathfrak a_i},
 \qquad
 w_i((\lambda-\lambda')b)\geq2d_i\geq d_i+1.
\]
Thus $(a+\lambda b)/\pi_i^{d_i}$ and
$(a+\lambda' b)/\pi_i^{d_i}$ have the same image in $L_i$.
For either lift, reduction modulo the maximal ideal gives
\[
 \overline{(a+\lambda b)/\pi_i^{d_i}}
   =\overline{a/\pi_i^{d_i}}
      +\bar\lambda\,\overline{b/\pi_i^{d_i}}.
\]
The valuation of $a+\lambda b$ is $d_i$ precisely when this
element of $L_i$ is nonzero.

At least one of the two coefficients on the right is nonzero.
If $\overline{b/\pi_i^{d_i}}=0$, the expression never vanishes.
Otherwise vanishing is equivalent to
\[
 \bar\lambda
 =-\overline{a/\pi_i^{d_i}}\,
      \bigl(\overline{b/\pi_i^{d_i}}\bigr)^{-1}
 \quad\text{in }L_i.
\]
The equation has a solution $\bar\lambda\in k$ only when its
right-hand side belongs to the subfield $k\subset L_i$.
Each of the $s$ maximal ideals therefore excludes at most one
element of $k$. In total at most $s$ elements of $k$ are excluded, and
$s<|k|$ ensures that its complement in $k$ is nonempty.
Choose $\bar\lambda$ in that complement, choose a lift
$\lambda\in R$, and let $x=a+\lambda b$, $y=b$.
The change-of-generators matrix
$\left(\begin{smallmatrix}1&\lambda\\0&1\end{smallmatrix}\right)$
is invertible over $R$. Hence $x,y$ generate $\mathfrak m$
and form a regular system of parameters. For every $i$,
\[
 xA_{\mathfrak a_i}
 =\pi_i^{d_i}A_{\mathfrak a_i}
 =\mathfrak mA_{\mathfrak a_i}.
\]
Equality after localization at every maximal ideal gives
$xA=\mathfrak mA$. Multiplication by $x$ is injective at
each $A_{\mathfrak a_i}$, hence on $A$.
\end{proof}

\begin{lemma}\label{lem:lift-residue-dvr}
Let $V$ be a noetherian DVR with uniformizer $\pi$ and residue
field $k$. For every finite field extension $L/k$, there is a
finite free local $V$-algebra $H$ which is a DVR with
uniformizer the image of $\pi$, together with a $k$-algebra
isomorphism $H/\pi H\xrightarrow{\sim}L$.
\end{lemma}

\begin{proof}
First suppose $L/k$ is simple, and choose a $k$-algebra
isomorphism $k[T]/(\bar f)\xrightarrow{\sim}L$ for a monic
irreducible polynomial $\bar f\in k[T]$. Lift its coefficients to a monic
polynomial $f\in V[T]$, and let $H=V[T]/(f)$.
Division by a monic polynomial shows that $H$ is free over
$V$ with basis $1,T,\ldots,T^{\deg(f)-1}$, and reduction
modulo $\pi$ gives the required isomorphism
$H/\pi H\simeq L$.

Every maximal ideal of $H$ lies over $(\pi)$, because $H$ is
finite over the local ring $V$. Since $H/\pi H$ is a field,
$H$ is local with maximal ideal $\pi H$. The injection
$V\to H$ is integral, so $\dim H=\dim V=1$
by \cite[\stackstag{00OK}]{Stacks}.
Its maximal ideal has one generator, hence $H$ is regular
local of dimension one and is a DVR
\cite[\stackstag{00PD}]{Stacks}.

For a general finite extension, choose a tower of simple
extensions from $k$ to $L$ and apply this construction at
each step. Each resulting DVR is finite free over the
preceding one, its uniformizer is still $\pi$, and its
residue field is the next field in the tower. Composition
gives the asserted finite free $V$-algebra and residue-field
isomorphism.
\end{proof}

\subsection{Two transverse divisors on a finite scheme}

\begin{lemma}\label{lem:fiber-product-curves}
Let $(R,\mathfrak m,k)$ be a noetherian local ring, and let
$A\ne0$ be a finite regular $R$-algebra whose maximal local
rings have dimension one. Write its maximal ideals as
$\mathfrak a_1,\ldots,\mathfrak a_s$, and let
$L_i=A/\mathfrak a_i$.
Let $y\in\mathfrak m$, and let $H_i$ be finite local
$R$-algebras which are DVRs with uniformizer the image of $y$,
equipped with $k$-algebra isomorphisms
$H_i/yH_i\xrightarrow{\sim}L_i$.
Let $H=\prod_iH_i$, and form the subring
\[
 S=\left\{(a,(b_i)_i)\in A\times H:
 a\bmod\mathfrak a_i=b_i\bmod yH_i\text{ in }L_i
 \text{ for every }i\right\},
\]
where the right-hand residues are viewed through the specified
isomorphisms. Let $p_A:S\to A$ and $p_H:S\to H$ be the
coordinate projections, and let
\[
 \rho:S\longrightarrow\prod_iL_i,
 \qquad (a,(b_i)_i)\longmapsto(a\bmod\mathfrak a_i)_i.
\]
Then $S$ is finite over $R$, both projections are surjective,
and their kernels satisfy
\[
\begin{aligned}
 I_A:=\ker p_A&=\{0\}\times\prod_i yH_i,\\
 I_H:=\ker p_H&=\Bigl(\bigcap_i\mathfrak a_i\Bigr)\times\{0\},\\
 I_AI_H&=0,
 & I_A+I_H&=\ker\rho.
\end{aligned}
\]
The closed subschemes $\Spec A=V(I_A)$ and
$\Spec H=V(I_H)$ cover $\Spec S$ and have scheme-theoretic
intersection $\Spec(\prod_iL_i)$.
The maximal ideals of $S$ are exactly
\[
 \mathfrak n_i=
 \ker\bigl(S\xrightarrow{\rho}\prod_jL_j\longrightarrow L_i\bigr).
\]
For each $i$, the projections induce an isomorphism
$S_{\mathfrak n_i}\simeq A_{\mathfrak a_i}\times_{L_i}H_i$,
and
\[
 \dim S_{\mathfrak n_i}=1,
 \qquad
 \frac{\mathfrak n_i}{\mathfrak n_i^2}
 \simeq
 \frac{\mathfrak a_iA_{\mathfrak a_i}}
      {\mathfrak a_i^2A_{\mathfrak a_i}}
 \oplus\frac{yH_i}{y^2H_i}.
\]
In particular, this cotangent space has dimension two over $L_i$.
\end{lemma}

\begin{proof}
To lift $a\in A$ along $p_A$, lift its $i$th residue to $H_i$
for every $i$. To lift $(b_i)_i\in H$ along $p_H$, use the
Chinese remainder theorem to choose $a\in A$ with the prescribed
residues $b_i\bmod yH_i$
\cite[\stackstag{00DT}]{Stacks}.
This also proves that $\rho$ is surjective.
The kernel formulas follow from the coordinate projections.
Multiplication is the multiplication of the subring $S\subset A\times H$;
in particular,
$(0,(b_i)_i)(a,0)=(0,0)$ for elements of $I_A$ and $I_H$.
Moreover, an element is in $\ker\rho$ precisely when its
$A$-coordinate belongs to $\bigcap_i\mathfrak a_i$ and its
$H_i$-coordinate belongs to $yH_i$ for every $i$.
Thus $I_AI_H=0$ and $I_A+I_H=\ker\rho$.

The difference of the residue maps gives an exact sequence of
$R$-modules
\[
 0\longrightarrow S\longrightarrow A\oplus H
 \xrightarrow{\ (a,(b_i)_i)\mapsto
                  (a\bmod\mathfrak a_i-b_i\bmod yH_i)_i\ }
 \prod_iL_i\longrightarrow0.
\]
Since $R$ is noetherian and $A\oplus H$ is finite over $R$,
$S$ is finite over $R$.
Every prime of $S$ contains $I_A$ or $I_H$, because their
product is zero. This proves the asserted cover by closed
subschemes. Their scheme-theoretic intersection has coordinate
ring $S/(I_A+I_H)\simeq\prod_iL_i$.
A maximal ideal containing $I_A$ is the inverse image of some
$\mathfrak a_i$; a maximal ideal containing $I_H$ is the inverse
image of
$H_1\times\cdots\times yH_i\times\cdots\times H_s$.
Both inverse images are $\mathfrak n_i$, proving the list of
maximal ideals.

Regard the displayed exact sequence as a sequence of
$S$-modules through $p_A,p_H,\rho$, and localize at
$\mathfrak n_i$. Localization is exact
\cite[\stackstag{00CS}]{Stacks}; the surjective projections
identify the resulting sequence with
\[
 0\longrightarrow S_{\mathfrak n_i}
 \longrightarrow A_{\mathfrak a_i}\oplus H_i
 \xrightarrow{\ (a,b)\mapsto\bar a-\bar b\ }
 L_i\longrightarrow0.
\]
Indeed, localizing the products $H$ and $\prod_jL_j$ at the
inverse image of the $i$th maximal ideal retains exactly
their $i$th factors. The kernel of the last map is the ring
$A_{\mathfrak a_i}\times_{L_i}H_i$, which gives the claimed
ring isomorphism.
Localization induces the canonical $L_i$-linear isomorphism
\[
 \frac{\mathfrak n_i}{\mathfrak n_i^2}
 \xrightarrow{\ \sim\ }
 \frac{\mathfrak n_iS_{\mathfrak n_i}}
      {\mathfrak n_i^2S_{\mathfrak n_i}},
 \qquad
 a+\mathfrak n_i^2\longmapsto
 a/1+\mathfrak n_i^2S_{\mathfrak n_i}.
\]
Indeed, $\mathfrak n_i/\mathfrak n_i^2$ is annihilated by
$\mathfrak n_i$, so every element of $S\setminus\mathfrak n_i$
acts invertibly.
Under the local fiber-product isomorphism, the maximal ideal
of $S_{\mathfrak n_i}$ and its square are, respectively,
\[
 \mathfrak a_iA_{\mathfrak a_i}\oplus yH_i,
 \qquad
 \mathfrak a_i^2A_{\mathfrak a_i}\oplus y^2H_i.
\]
The mixed products vanish, so quotienting gives the asserted
cotangent-space isomorphism. Each summand is one-dimensional
over $L_i$, since both local rings are DVRs.

Every chain of primes in $S_{\mathfrak n_i}$ lies in one of
the two closed subsets corresponding to $A_{\mathfrak a_i}$
and $H_i$: its smallest prime contains one of the projection
kernels, and hence so does every prime in the chain.
Both quotients have dimension one. They also provide chains
of length one, so $\dim S_{\mathfrak n_i}=1$.
\end{proof}

\begin{lemma}\label{lem:regular-surface-neighborhood}
Let $(R,\mathfrak m,k)$ be a regular local ring of dimension two,
and let $S\ne0$ be a finite $R$-algebra with maximal ideals
$\mathfrak n_1,\ldots,\mathfrak n_s$ and residue fields
$L_i=S/\mathfrak n_i$.
Suppose $\dim_{L_i}(\mathfrak n_i/\mathfrak n_i^2)=2$ for
every $i$. There are an affine scheme $W$ of finite type over
$R$ and a closed immersion $j:\Spec S\hookrightarrow W$ such
that $\mathcal O_{W,j(\mathfrak n_i)}$ is regular local of
dimension two for every $i$.
\end{lemma}

\begin{proof}
Choose $r\in\mathbf N$ and a surjective $R$-algebra homomorphism
$\varphi:P=R[Z_1,\ldots,Z_r]\to S$.
Let $I=\ker\varphi$ and
$\mathfrak q_i=\varphi^{-1}(\mathfrak n_i)$.
Since $S$ is finite over the local ring $R$, each
$\mathfrak n_i$ lies over $\mathfrak m$ and $L_i/k$ is finite.
The quotient map $P\to P/\mathfrak q_i\simeq L_i$ therefore
factors as
\[
 P\longrightarrow P/\mathfrak mP=k[Z_1,\ldots,Z_r]
 \longrightarrow P/\mathfrak q_i\simeq L_i.
\]
In particular, $\mathfrak q_i/\mathfrak mP$ is a maximal ideal,
and
\[
 P_{\mathfrak q_i}/\mathfrak mP_{\mathfrak q_i}
 \simeq k[Z_1,\ldots,Z_r]_{\mathfrak q_i/\mathfrak mP}
\]
is regular local of dimension $r$
\cite[\stackstag{00OP}]{Stacks}.
The map $R\to P_{\mathfrak q_i}$ is flat and local.
The local dimension formula gives
$\dim P_{\mathfrak q_i}=2+r$
\cite[\stackstag{00ON}]{Stacks}.
Localization identifies
$\mathfrak q_i/\mathfrak q_i^2$ with
$\mathfrak q_iP_{\mathfrak q_i}/\mathfrak q_i^2P_{\mathfrak q_i}$
as $L_i$-vector spaces, since $\mathfrak q_i$ annihilates
the former quotient.
The right-exact sequence of cotangent spaces
\[
 (\mathfrak m/\mathfrak m^2)\otimes_kL_i
 \longrightarrow\mathfrak q_i/\mathfrak q_i^2
 \longrightarrow
 \mathfrak q_i/(\mathfrak q_i^2+\mathfrak mP)
 \longrightarrow0
\]
shows that the maximal ideal of $P_{\mathfrak q_i}$ has at
most $2+r$ generators: the first and last vector spaces have
dimensions $2$ and $r$. Consequently $P_{\mathfrak q_i}$ is
regular local of dimension $2+r$.

The surjection $\varphi$ induces an exact sequence
\[
 0\longrightarrow
 \frac{I+\mathfrak q_i^2}{\mathfrak q_i^2}
 \longrightarrow\frac{\mathfrak q_i}{\mathfrak q_i^2}
 \longrightarrow\frac{\mathfrak n_i}{\mathfrak n_i^2}
 \longrightarrow0.
\]
The last map sends the class of $a\in\mathfrak q_i$ to the
class of $\varphi(a)$; the inverse image of
$\mathfrak n_i^2$ is $I+\mathfrak q_i^2$.
Its kernel thus has dimension $r$ over $L_i$.
Choose $f_{i,1},\ldots,f_{i,r}\in I$ whose classes form a
basis of that kernel.
The ideals $\mathfrak q_i^2$ are pairwise comaximal: a maximal
ideal containing $\mathfrak q_i^2+\mathfrak q_{i'}^2$ would
contain both distinct maximal ideals $\mathfrak q_i$ and
$\mathfrak q_{i'}$.
The Chinese remainder theorem
\cite[\stackstag{00DT}]{Stacks} therefore gives elements
$u_i\in P$ satisfying
\[
 u_i\equiv1\pmod{\mathfrak q_i^2},
 \qquad
 u_i\equiv0\pmod{\mathfrak q_{i'}^2}\quad(i'\ne i).
\]
For $1\leq \nu\leq r$, let
$f_\nu=\sum_{i=1}^s u_i f_{i,\nu}\in I$.
Then $f_\nu\equiv f_{i,\nu}\pmod{\mathfrak q_i^2}$ for every
$i,\nu$. Thus the classes of $f_1,\ldots,f_r$ form a basis of
$(I+\mathfrak q_i^2)/\mathfrak q_i^2$ at each $i$.

Let $W=\Spec(P/(f_1,\ldots,f_r))$.
Since every $f_\nu$ belongs to $I$, $\varphi$ factors through a
surjection $P/(f_1,\ldots,f_r)\to S$, which defines the closed
immersion $j$.
The point $z_i=j(\mathfrak n_i)$ corresponds to the maximal
ideal $\mathfrak q_i/(f_1,\ldots,f_r)$, and
\[
 \mathcal O_{W,z_i}
 \simeq P_{\mathfrak q_i}/(f_1,\ldots,f_r)P_{\mathfrak q_i}.
\]
The independent classes of $f_1,\ldots,f_r$ extend to a basis
of $\mathfrak q_i/\mathfrak q_i^2$. Nakayama's lemma
\cite[\stackstag{00DV}, (8)]{Stacks} therefore
extends them to a minimal generating set of
$\mathfrak q_iP_{\mathfrak q_i}$, which is a regular system
of parameters. The displayed quotient is consequently regular
local of dimension $(r+2)-r=2$
\cite[\stackstag{00NQ}]{Stacks}.
\end{proof}

\begin{lemma}\label{lem:quasifinite-transverse-neighborhood}
Use the notation and hypotheses of \Cref{lem:fiber-product-curves}.
Suppose in addition that $R$ is regular local of dimension two,
that $x,y$ are regular parameters with $xA=\mathfrak mA$, and
that $xH=0$.
Let $j:\Spec S\hookrightarrow W$ be a closed immersion into
an affine scheme of finite type over $R$ such that, for
$z_i=j(\mathfrak n_i)$, each $\mathcal O_{W,z_i}$ is regular
local of dimension two.
Then the composite closed immersions
$j_A:\Spec A\hookrightarrow W$ and
$j_H:\Spec H\hookrightarrow W$ are effective Cartier divisors.
Their scheme-theoretic intersection is $\Spec(\prod_iL_i)$,
and their local equations at $z_i$ form a regular system of
parameters of $\mathcal O_{W,z_i}$.
There is a principal open $W^\circ\subset W$ containing
$j(\Spec S)$ for which $W^\circ\to\Spec R$ is quasi-finite.
\end{lemma}

\begin{proof}
The two closed immersions have ideals
\[
\begin{aligned}
 J_A&=\ker\bigl(\Gamma(W,\mathcal O_W)
       \xrightarrow{j^\#}S\xrightarrow{p_A}A\bigr),\\
 J_H&=\ker\bigl(\Gamma(W,\mathcal O_W)
       \xrightarrow{j^\#}S\xrightarrow{p_H}H\bigr).
\end{aligned}
\]
Localizing the corresponding quotient maps at $z_i$ gives
\[
\begin{aligned}
 0&\longrightarrow J_A\mathcal O_{W,z_i}
 \longrightarrow\mathcal O_{W,z_i}
 \longrightarrow A_{\mathfrak a_i}\longrightarrow0,\\
 0&\longrightarrow J_H\mathcal O_{W,z_i}
 \longrightarrow\mathcal O_{W,z_i}
 \longrightarrow H_i\longrightarrow0.
\end{aligned}
\]
Each quotient is regular local of dimension one. By
\cite[\stackstag{00NR}]{Stacks}, there are nonzerodivisors
$h_i,v_i\in\mathcal O_{W,z_i}$ such that
\[
 J_A\mathcal O_{W,z_i}=h_i\mathcal O_{W,z_i},
 \qquad
 J_H\mathcal O_{W,z_i}=v_i\mathcal O_{W,z_i}.
\]
The surjection $j^\#$ sends $J_A,J_H$ onto $I_A,I_H$,
respectively, and its kernel is contained in both ideals.
Consequently
\[
\begin{aligned}
 \Gamma(W,\mathcal O_W)/(J_A+J_H)
   &\simeq S/(I_A+I_H)\simeq\prod_iL_i,\\
 \mathcal O_{W,z_i}/(h_i,v_i)
   &\simeq S_{\mathfrak n_i}/(I_A+I_H)S_{\mathfrak n_i}
    \simeq L_i.
\end{aligned}
\]
The first line proves the intersection assertion. The second
shows that $h_i,v_i$ generate the maximal ideal of the regular
local ring $\mathcal O_{W,z_i}$ of dimension two, and hence
form a regular system of parameters.

For a point $w\in j_A(\Spec A)$, choose a maximal ideal
$\mathfrak a_i$ containing the corresponding prime of $A$.
Then $w$ generalizes $z_i$, and the map
$\mathcal O_{W,z_i}\to\mathcal O_{W,w}$ is a localization.
Thus $J_A\mathcal O_{W,w}=h_i\mathcal O_{W,w}$, with $h_i$
still a nonzerodivisor. Outside $j_A(\Spec A)$, the ideal
$J_A$ has unit stalks. Hence every stalk of its associated
ideal sheaf is free of rank one. Since $W$ is noetherian and
$J_A$ is finitely presented, this sheaf is invertible
\cite[\stackstag{00NX}]{Stacks}.
The same argument applies to $J_H$, using the points of
$\Spec H_i$ and their closed points $z_i$.
This proves that the two closed subschemes are effective
Cartier divisors \cite[\stackstag{01WR}]{Stacks}.

The equality $xA=\mathfrak mA$ identifies $A/xA$ with the
finite-dimensional $k$-algebra $A/\mathfrak mA$.
The image of $x$ in each DVR $A_{\mathfrak a_i}$ is nonzero:
otherwise this DVR would be a localization of the Artinian
ring $A/xA$. Therefore $x$ is a nonzerodivisor on $A$.
Since $y\in xA$, the equation $x(y/x)=y$ defines a unique
element $y/x\in A$.
The homomorphism $\Gamma(W,\mathcal O_W)\to A$ is surjective;
choose $c\in\Gamma(W,\mathcal O_W)$ whose image is $y/x$.
Then $y-cx\in J_A$, so for each $i$ there is
$u_i\in\mathcal O_{W,z_i}$ with
\[
 y-cx=h_i u_i.
\]
Reduction under $\mathcal O_{W,z_i}\to H_i$ gives
\[
 y=(h_i\bmod v_i)(u_i\bmod v_i),
\]
because $xH_i=0$.
The image $h_i\bmod v_i$ generates the maximal ideal of
$H_i\simeq\mathcal O_{W,z_i}/v_i\mathcal O_{W,z_i}$, since
$h_i,v_i$ are regular parameters. Both that image and $y$
are uniformizers of the DVR $H_i$. It follows that
$u_i\bmod v_i\in H_i^\times$.
The quotient map is local, so $u_i\in\mathcal O_{W,z_i}^\times$.
Hence
\[
 \mathfrak m\mathcal O_{W,z_i}
 =(x,y)\mathcal O_{W,z_i}
 =(x,y-cx)\mathcal O_{W,z_i}
 =(x,h_i)\mathcal O_{W,z_i},
\]
and the map to $A_{\mathfrak a_i}$ induces an isomorphism
\[
 \mathcal O_{W,z_i}/\mathfrak m\mathcal O_{W,z_i}
 \simeq (A/xA)_{\mathfrak a_i}.
\]
This is a zero-dimensional local ring with residue field
$L_i$, finite over $k$. The point $z_i$ is closed in the
closed fiber, and the displayed local ring has no other
prime. Thus no other point of that fiber specializes to
$z_i$, so $W\to\Spec R$ is quasi-finite at $z_i$
\cite[\stackstag{01TH}]{Stacks}.

Let $Q\subset W$ be the locus where $W\to\Spec R$ is
quasi-finite. It is open by
\cite[\stackstag{01TI}]{Stacks} and contains every $z_i$.
Every prime of $S$ lies in some maximal ideal
$\mathfrak n_i$, so every point of $j(\Spec S)$ generalizes
one of these $z_i$. Since $Q$ is open,
$j(\Spec S)\subset Q$.
Let $J\subset\Gamma(W,\mathcal O_W)$ be the radical ideal
defining $W\setminus Q$, and let $J_S=\ker j^\#$.
The closed sets $V(J)$ and $V(J_S)$ are disjoint. If
$J+J_S$ were proper, a maximal ideal containing it would
give a point in their intersection. Therefore
$J+J_S=\Gamma(W,\mathcal O_W)$.
Choose $t\in J$ such that $1-t\in J_S$ and let
\[
 W^\circ=\Spec\bigl(\Gamma(W,\mathcal O_W)[1/t]\bigr).
\]
Since $t$ restricts to $1$ on $\Spec S$, this principal open
contains $j(\Spec S)$; since $t\in J$, it is contained in $Q$.
It is affine and of finite type over $R$, and its morphism
to $\Spec R$ is quasi-finite at every point. Thus that
morphism is quasi-finite.
\end{proof}

\Cref{lem:parameter-normalization,lem:lift-residue-dvr} supply
the parameters and auxiliary DVRs in \cref{lem:joint-surface} whenever
the residue field has more elements than the finite algebra
has maximal ideals.

\begin{lemma}\label{lem:joint-surface}
Let $(R,\mathfrak m,k)$ be a regular local ring of dimension two,
and let $A$ be a finite regular $R$-algebra whose maximal local
rings all have dimension one. Write its maximal ideals as
$\mathfrak a_1,\ldots,\mathfrak a_s$ and their residue fields as
$L_i=A/\mathfrak a_i$.
Let $x,y$ be regular parameters of $R$ with
$xA=\mathfrak mA$.
For each $i$, let $H_i$ be a finite local $R/(x)$-algebra
which is a DVR with uniformizer the image of $y$, equipped with
a $k$-algebra isomorphism $H_i/yH_i\xrightarrow{\sim}L_i$.

There are a finite $R$-algebra $B$, nonzerodivisors $h,v\in B$,
and $R$-algebra isomorphisms
\[
 B/hB\xrightarrow{\sim}A,
 \qquad
 B/vB\xrightarrow{\sim}\prod_{i=1}^sH_i,
 \qquad
 B/(h,v)\xrightarrow{\sim}\prod_{i=1}^sL_i,
\]
compatible with the residue homomorphisms from $A$ and
$\prod_iH_i$ to $\prod_iL_i$.
For $z_i=\ker(B\to L_i)$, the local ring $B_{z_i}$ is regular
of dimension two, with regular parameters $h,v$.
At every other maximal ideal of $B$, both $h$ and $v$ are units.
\end{lemma}

\begin{proof}
If $A=0$, take $B=R$ and $h=v=1$. Suppose henceforth that
$A\ne0$.
Form $H=\prod_iH_i$ and $S$ as in
\Cref{lem:fiber-product-curves}, with their maps
$p_A,p_H,\rho$ and kernels $I_A,I_H$.
\Cref{lem:fiber-product-curves} gives a finite $R$-algebra $S$ whose cotangent
spaces at all its maximal ideals $\mathfrak n_i$ have
dimension two. Apply \Cref{lem:regular-surface-neighborhood}
to obtain $j:\Spec S\hookrightarrow W$ with
$\mathcal O_{W,j(\mathfrak n_i)}$ regular local of dimension
two. Since $xH=0$, \Cref{lem:quasifinite-transverse-neighborhood}
gives an affine quasi-finite open $W^\circ\subset W$ containing
$\Spec S$, on which $\Spec A$ and $\Spec H$ are effective
Cartier divisors with the asserted local parameter systems.

By \Cref{lem:finite-compactification}, there are a finite
$R$-algebra $B$ and an open immersion
$W^\circ\hookrightarrow\Spec B$.
\Cref{lem:finite-compactification} also shows that the composite immersion
$\Spec S\hookrightarrow\Spec B$ is closed, since $S$ is
finite over $R$. Denote its surjective homomorphism by
$\psi:B\to S$.
The ideals of $\Spec A$ and $\Spec H$ in $B$ are
$\psi^{-1}(I_A)$ and $\psi^{-1}(I_H)$; by the Cartier
assertion of \Cref{lem:finite-compactification}, both ideals
are invertible.
Since $B$ is finite over the local ring $R$, it is semilocal.
By \Cref{lem:semilocal-facts}\textup{(ii)}, choose
nonzerodivisors $h,v\in B$ such that
\[
 hB=\psi^{-1}(I_A),
 \qquad vB=\psi^{-1}(I_H).
\]
The maps $p_A\psi,p_H\psi,\rho\psi$ then give compatible
$R$-algebra isomorphisms
\[
 B/hB\simeq A,
 \qquad B/vB\simeq H,
 \qquad
 B/(h,v)\simeq S/(I_A+I_H)\simeq\prod_iL_i.
\]

For $z_i=\psi^{-1}(\mathfrak n_i)$, the open immersion
identifies $B_{z_i}$ with $\mathcal O_{W,j(\mathfrak n_i)}$.
It is therefore regular local of dimension two.
The localizations of $h,v$ generate the two Cartier ideals,
whose local equations form a regular system of parameters
by \Cref{lem:quasifinite-transverse-neighborhood}; hence so
do $h,v$.
A maximal ideal of $B$ containing $h$ corresponds under
$B/hB\simeq A$ to some $\mathfrak a_i$, whose inverse image
is $z_i$. Similarly, a maximal ideal containing $v$ is one
of the $z_i$. At every other maximal ideal both elements
are therefore units.
\end{proof}

\subsection{A transverse curve carrying a prescribed class}

\begin{lemma}[Finite DVR quotients]\label{lem:finite-dvr-quotient}
Let $B$ be a noetherian semilocal ring, and let $z$ be a maximal
ideal such that $B_z$ is regular local of dimension two.
Let $A$ be a finite $B$-algebra which is a DVR with maximal
ideal $\mathfrak m_A$. Assume that
\[
 zA=\mathfrak m_A,
 \qquad B/z\xrightarrow{\ \sim\ }A/\mathfrak m_A
\]
under the homomorphism induced by $B\to A$.
Let $t\in z$ have nonzero image in $zB_z/z^2B_z$, and suppose
that its image in $A$ belongs to $\mathfrak m_A^2$.
Then there is a nonzerodivisor $e\in B$ such that
$B\to A$ induces an isomorphism $B/eB\xrightarrow{\sim}A$,
\[
 e\equiv t\pmod{z^2B_z},
\]
and $e$ is a unit in $B_{\mathfrak n}$ for every maximal
ideal $\mathfrak n\ne z$ of $B$.
\end{lemma}

\begin{proof}
The residue-field hypothesis gives
$(B\to A)^{-1}(\mathfrak m_A)=z$.
Every element of $B\setminus z$ therefore maps to a unit of
$A$, so the homomorphism $B\to A$ extends to $B_z\to A$.
The canonical map $A\otimes_B B_z\to A$ is an isomorphism.
Since $A$ is finite over $B_z$ and
$B_z/zB_z\to A/zA$ is an isomorphism, Nakayama's lemma
\cite[\stackstag{00DV}, (6)]{Stacks} makes $B_z\to A$
surjective.

For a maximal ideal $\mathfrak n\ne z$ of $B$, choose
$s\in\mathfrak n\setminus z$.
Its image in $A$ is a unit, so $\mathfrak nA=A$.
The finite $B_{\mathfrak n}$-module $A\otimes_B B_{\mathfrak n}$
therefore vanishes by
\cite[\stackstag{00DV}, (2)]{Stacks}.
The cokernel of $B\to A$ vanishes after localization at every
maximal ideal of $B$, and hence $B\to A$ is surjective.

Let $J=\ker(B\to A)$.
The quotient map induces an isomorphism
\begin{equation}\label{eq:coefficient-curve-quotient-map}
 B_z/JB_z\xrightarrow{\ \sim\ }A.
\end{equation}
By \cite[\stackstag{00NR}]{Stacks}, $JB_z$ is generated by
one regular parameter of $B_z$.
For every maximal ideal $\mathfrak n\ne z$, the equality
$A\otimes_B B_{\mathfrak n}=0$ gives
$JB_{\mathfrak n}=B_{\mathfrak n}$.
The ideal $J$ is finitely presented because $B$ is noetherian.
Its localization at every maximal ideal is free of rank one,
so $J$ is invertible by \cite[\stackstag{00NX}, (5)]{Stacks}.
Choose a nonzerodivisor $e_0\in B$ such that $J=e_0B$, using
\Cref{lem:semilocal-facts}\textup{(ii)}.
The element $e_0/1$ is a regular parameter of $B_z$.

The surjection $B_z\to A$ inducing
\eqref{eq:coefficient-curve-quotient-map} maps $zB_z$ onto
$\mathfrak m_A$ and $z^2B_z$ onto $\mathfrak m_A^2$.
Its kernel is $JB_z$, so
\[
 (B_z\to A)^{-1}(\mathfrak m_A^2)=JB_z+z^2B_z.
\]
It induces the exact sequence of $B/z$-vector spaces
\[
 0\longrightarrow
 \frac{JB_z+z^2B_z}{z^2B_z}
 \longrightarrow \frac{zB_z}{z^2B_z}
 \longrightarrow \frac{\mathfrak m_A}{\mathfrak m_A^2}
 \longrightarrow0,
\]
where the last map sends the class of $a\in zB_z$ to the
class of its image in $A$.
The middle and right vector spaces have dimensions two and
one, respectively. The left vector space therefore has
dimension one.
The nonzero class $t+z^2B_z$ belongs to this kernel by the
assumption on the image of $t$ in $A$.
Both $t+z^2B_z$ and $e_0+z^2B_z$ consequently generate the
kernel. There is $\lambda\in(B/z)^\times$ such that
\[
 e_0+z^2B_z=\lambda(t+z^2B_z).
\]
By \Cref{lem:semilocal-facts}\textup{(i)}, choose
$u\in B^\times$ with $u+z=\lambda^{-1}$, and define $e=ue_0$.
Then
\[
 eB=J,
 \qquad
 e+z^2B_z=(u+z)\lambda(t+z^2B_z)=t+z^2B_z.
\]
The element $e$ is a nonzerodivisor. For every maximal ideal
$\mathfrak n\ne z$, the equality $eB_{\mathfrak n}=B_{\mathfrak n}$
makes $e$ a unit in $B_{\mathfrak n}$.
\end{proof}

\begin{lemma}[Curves in an \'etale neighborhood]\label{lem:etale-regular-curve}
Let $B$ be a noetherian semilocal ring, let $z$ be a maximal
ideal such that $B_z$ is regular local of dimension two,
and let $t\in z$ have nonzero image in $zB_z/z^2B_z$.
Let $C_0$ be an \'etale $B$-algebra for which the canonical
map $B/z\to C_0/zC_0$ is an isomorphism.
There are a nonzerodivisor $e\in B$ and a $B$-algebra
homomorphism $C_0\to B/eB$ such that $B/eB$ is a DVR with
maximal ideal $z/eB$, $e\equiv t\pmod{z^2B_z}$, and
\[
\begin{tikzcd}
C_0\ar[r]\ar[d]&B/eB\ar[d]\\
C_0/zC_0\ar[r,"\sim"]&B/z
\end{tikzcd}
\]
commutes. The lower arrow is the inverse of the canonical
map $B/z\to C_0/zC_0$.
Moreover, $e$ is a unit in $B_{\mathfrak n}$ for every
maximal ideal $\mathfrak n\ne z$ of $B$.
\end{lemma}

\begin{proof}
\emph{Selecting and compactifying the neighborhood.}
For every maximal ideal $\mathfrak n$ of $B$, the fiber
$C_0/\mathfrak nC_0$ is a finite product of finite separable
extensions of $B/\mathfrak n$
\cite[\stackstag{00U3}]{Stacks}.
Since $B$ is semilocal, there are finitely many maximal ideals of $C_0$ above
maximal ideals of $B$, and the only one above $z$ is $zC_0$.
The Chinese remainder theorem \cite[\stackstag{00DT}]{Stacks}
gives $f\in C_0$ congruent to
one modulo $zC_0$ and to zero modulo every maximal ideal of
$C_0$ above a maximal ideal of $B$ different from $z$.
Let $C=C_0[1/f]$, with its localization homomorphism $C_0\to C$.
The induced maps
\[
 B/z\xrightarrow{\ \sim\ }C_0/zC_0
     \xrightarrow{\ \sim\ }C/zC
\]
are isomorphisms, since $f$ has image one in $C_0/zC_0$.
Localizing the other fibers at $f$ gives
\begin{equation}\label{eq:coefficient-curve-fibers}
 C/\mathfrak nC=0
 \quad\text{for every maximal ideal $\mathfrak n\ne z$ of $B$}.
\end{equation}
The map $B\to C$ is \'etale
\cite[\stackstag{00U2}, (1) and (2)]{Stacks}, hence quasi-finite
and of finite type \cite[\stackstag{00U5}]{Stacks}.
By \Cref{lem:finite-compactification}, there is a finite
$B$-algebra $B'$ and a $B$-morphism
$\Spec C\hookrightarrow\Spec B'$ which is an open immersion.

Define
\[
 z'=\ker(B'\longrightarrow C\longrightarrow C/zC).
\]
The composite is surjective because its restriction to $B$
is the quotient onto $B/z$ followed by $B/z\xrightarrow{\sim}C/zC$.
Consequently $z'$ is maximal, and
\[
 (B\to B')^{-1}(z')=z,
 \qquad (B'\to C)^{-1}(zC)=z'.
\]
The induced residue homomorphisms are isomorphisms:
\[
 B/z\xrightarrow{\ \sim\ }B'/z'
       \xrightarrow{\ \sim\ }C/zC.
\]
If a maximal ideal $\mathfrak n'$ of $B'$ lies in $\Spec C$,
let $\mathfrak q\subset C$ be the corresponding prime.
Its contractions satisfy
\[
 (B'\to C)^{-1}(\mathfrak q)=\mathfrak n',
 \qquad
 (B\to C)^{-1}(\mathfrak q)
   =(B\to B')^{-1}(\mathfrak n').
\]
The last ideal is maximal because $B'$ is finite over $B$
\cite[\stackstag{00GR}]{Stacks}.
By \eqref{eq:coefficient-curve-fibers}, this maximal ideal is
$z$. Since $\Spec(C/zC)$ consists of the single point $zC$,
one has $\mathfrak q=zC$ and $\mathfrak n'=z'$.
Thus $z'$ is the only maximal ideal of $B'$ lying in $\Spec C$.

\smallskip
\noindent\emph{A regular divisor inside the neighborhood.}
The open immersion $\Spec C\hookrightarrow\Spec B'$
induces an isomorphism
$B'_{z'}\xrightarrow{\sim}C_{zC}$.
Hence $B_z\to B'_{z'}$ is essentially \'etale and flat
\cite[\stackstag{00U2}, (6)]{Stacks}.
The ring $B'_{z'}$ is regular local of dimension two
\cite[\stackstag{07QP}, \stackstag{0AH0}]{Stacks}.
The open immersion and localization induce the isomorphisms
\[
 B'_{z'}/zB'_{z'}\xrightarrow{\ \sim\ }C_{zC}/zC_{zC}
 \xleftarrow{\ \sim\ }C/zC.
\]
Thus $zB'_{z'}=z'B'_{z'}$, and the residue homomorphism
\[
 B_z/zB_z\xrightarrow{\ \sim\ }B'_{z'}/z'B'_{z'}
\]
is induced by the isomorphism $B/z\to B'/z'$.
Flatness of $B_z\to B'_{z'}$ gives
\[
 (zB_z/z^2B_z)\otimes_{B_z}B'_{z'}
 \xrightarrow{\ \sim\ }
 zB'_{z'}/z^2B'_{z'}
 =z'B'_{z'}/z'^2B'_{z'}.
\]
Because $zB_z$ annihilates $zB_z/z^2B_z$, the isomorphism
$B_z/zB_z\xrightarrow{\sim}B'_{z'}/z'B'_{z'}$ identifies
$(zB_z/z^2B_z)\otimes_{B_z}B'_{z'}$ with $zB_z/z^2B_z$.
We obtain the canonical $B/z$-linear isomorphism
\begin{equation}\label{eq:coefficient-curve-cotangent}
 zB_z/z^2B_z
 \xrightarrow{\ \sim\ }z'B'_{z'}/z'^2B'_{z'},
 \qquad a+z^2B_z\longmapsto a+z'^2B'_{z'}.
\end{equation}
Here $a\in zB_z$, and the class on the right is formed after
applying $B_z\to B'_{z'}$.

Let $I\subset B'$ be the radical ideal defining
$\Spec B'\setminus\Spec C$.
Since $I\not\subset z'$ and $\sqrt{z'^2}=z'$, the ideals
$I$ and $z'^2$ are comaximal.
By the Chinese remainder theorem \cite[\stackstag{00DT}]{Stacks},
choose $e'\in B'$ so that
\[
 e'\equiv t\pmod{z'^2},
 \qquad e'\equiv1\pmod{I}.
\]
In particular, $e'\in z'$.
The isomorphism \eqref{eq:coefficient-curve-cotangent} sends
the nonzero class $t+z^2B_z$ to
\[
 t+z'^2B'_{z'}=e'+z'^2B'_{z'}\ne0.
\]
Choose $w\in z'B'_{z'}$ so that the classes of $e'$ and $w$
form a basis of $z'B'_{z'}/z'^2B'_{z'}$.
Nakayama's lemma \cite[\stackstag{00DV}, (8)]{Stacks} gives
$z'B'_{z'}=(e',w)B'_{z'}$.
By \cite[\stackstag{00NQ}, \stackstag{00PD}]{Stacks},
$B'_{z'}/e'B'_{z'}$ is a DVR.
Every maximal ideal of $B'$ other than $z'$ contains $I$,
and hence does not contain $e'$.
Therefore $B'/e'B'$ is local with maximal ideal $z'/e'B'$,
and its localization homomorphism is an isomorphism
\begin{equation}\label{eq:coefficient-curve-local-quotient}
 B'/e'B'\xrightarrow{\ \sim\ }B'_{z'}/e'B'_{z'}.
\end{equation}
In particular, $B'/e'B'$ is a DVR.
The relation $(e',I)=B'$ shows that
$\Spec(B'/e'B')\subset\Spec C$.
The closed immersion into this open subscheme gives a
$B'$-algebra homomorphism $C\to B'/e'B'$.

Under \eqref{eq:coefficient-curve-local-quotient}, the equality
$zB'_{z'}=z'B'_{z'}$ gives
\[
 z(B'/e'B')=z'/e'B',
 \qquad
 B/z\xrightarrow{\ \sim\ }
 (B'/e'B')/(z'/e'B')\xrightarrow{\ \sim\ }B'/z'.
\]
The composite in this display is induced by $B\to B'$.
The image of $t$ in $B'/e'B'$ belongs to $(z'/e'B')^2$:
under \eqref{eq:coefficient-curve-local-quotient}, this follows from
$t-e'\in z'^2B'_{z'}$.
Apply \Cref{lem:finite-dvr-quotient} to the finite
$B$-algebra $B'/e'B'$ and the element $t$.
It gives a nonzerodivisor $e$ with the asserted congruence
and unit properties, and a $B$-algebra isomorphism
$B/eB\xrightarrow{\sim}B'/e'B'$.
Define $C_0\to B/eB$ as the composite
\[
 C_0\longrightarrow C\longrightarrow B'/e'B'
 \xrightarrow{\ \sim\ }B/eB,
\]
where the last arrow is the inverse of this isomorphism.
Reduction to the residue fields gives the commutative diagram
\[
\begin{tikzcd}[column sep=large]
C_0\ar[r]\ar[d]&C\ar[r]\ar[d]&B'/e'B'\ar[d]\\
C_0/zC_0\ar[r,"\sim"]&C/zC\ar[r,"\sim"]&B'/z'.
\end{tikzcd}
\]
The lower-right arrow is the inverse of the isomorphism
$B'/z'\to C/zC$ induced by $B'\to C$: its composite with that
isomorphism is the identity because
$B'\to C\to B'/e'B'$ is the quotient homomorphism.
The identification $B'/z'\simeq B/z$ therefore gives the
commutative square in the statement.
\end{proof}

\begin{lemma}\label{lem:coefficient-curve}
Let $B$ be a noetherian semilocal ring, let $z$ be a maximal
ideal for which $B_z$ is regular local of dimension two, and
let $h,v\in B$ induce regular parameters of $B_z$.
Let $L=B/z$, and let $N\geq2$ be a natural number invertible in $B$.
For every $q\in\mathbf N$ and $b\in K_q(L;\Z/N)$, there are
a nonzerodivisor $e\in B$ and $b'\in K_q(B/eB;\Z/N)$ such that
$B/eB$ is a DVR with maximal ideal $z/eB$,
\[
 e\equiv h-v\pmod{z^2B_z},
 \qquad
 b'\longmapsto b
 \quad\text{under }K_q(B/eB;\Z/N)\longrightarrow K_q(B/z;\Z/N).
\]
Moreover, $e$ is a unit at every maximal ideal of $B$ other than $z$.
\end{lemma}

\begin{proof}
Since $L$ is a field, the comparison
$K^{\mathrm{cn}}(L)\to K(L)$ is an equivalence.
By \Cref{lem:etale-coefficient-lift}, there are an \'etale
$B$-algebra $C_0$ and a class
$c_0\in K_q^{\mathrm{cn}}(C_0;\Z/N)$ such that
$B/z\to C_0/zC_0$ is an isomorphism and the composite
\[
 K_q^{\mathrm{cn}}(C_0;\Z/N)
 \longrightarrow K_q^{\mathrm{cn}}(C_0/zC_0;\Z/N)
 \xrightarrow{\ \sim\ }K_q(L;\Z/N)
\]
sends $c_0$ to $b$.
Since $(B\to B_z)^{-1}(zB_z)=z$, one has $h,v\in z$.
The cosets $h+z^2B_z$ and $v+z^2B_z$ form a basis of
$zB_z/z^2B_z$ over $L$,
so $h-v+z^2B_z\ne0$.
Apply \Cref{lem:etale-regular-curve} with $t=h-v$.
It gives a nonzerodivisor $e$ and a $B$-algebra homomorphism
$C_0\to B/eB$ with the required geometric properties.
Let $b'$ be the image of $c_0$ under
\[
 K_q^{\mathrm{cn}}(C_0;\Z/N)
 \longrightarrow K_q^{\mathrm{cn}}(B/eB;\Z/N)
 \xrightarrow{\ \sim\ }K_q(B/eB;\Z/N).
\]
The last map is an isomorphism because $B/eB$ is a DVR.
The commutative square in \Cref{lem:etale-regular-curve}
shows that the image of $b'$ under
$K_q(B/eB;\Z/N)\to K_q(B/z;\Z/N)$ is $b$.
\end{proof}

\section{Cancellation of residues and vanishing for curves}\label{sec:curves}

\subsection{The transfer relation on the normalization}

Fix a regular local ring $(R,\mathfrak m,k)$ of dimension two
and a natural number $N\geq2$ invertible in $R$.
Let $D\subset\Spec R$ be a reduced closed curve with
finite normalization $\Spec A\to D$.
The ring $A$ is regular and semilocal: its local rings at
closed points are one-dimensional noetherian normal local
domains, hence DVRs \cite[\stackstag{00PD}]{Stacks}.
Write its maximal ideals as $\mathfrak a_1,\ldots,\mathfrak a_s$
and put $L_j=A/\mathfrak a_j$ for $1\leq j\leq s$.
All the closed points of $\Spec A$ lie over $\mathfrak m$.

Let $D^{(0)}$ denote the finite set of generic points of $D$.
Every nonclosed point of the reduced local curve $D$ is
generic, and its local ring is its residue field.
Normalization therefore identifies the open subschemes
\[
 D\setminus\{\mathfrak m\}
 \simeq\Spec A\setminus\{\mathfrak a_1,\ldots,\mathfrak a_s\}
 \simeq\coprod_{\eta\in D^{(0)}}\Spec\kappa(\eta).
\]
The generic restriction maps in coherent $G$-theory are
\[
 G_m(A;\Z/N)\longrightarrow
 \bigoplus_{\eta\in D^{(0)}}G_m(\kappa(\eta);\Z/N)
 \longleftarrow G_m(D;\Z/N).
\]
Both arrows are induced by restriction to these open subschemes.
We compose them with
\[
 \bigoplus_{\eta\in D^{(0)}}G_m(\kappa(\eta);\Z/N)
 \xrightarrow{\ \bigoplus_\eta\operatorname{Cartan}^{-1}\ }
 \bigoplus_{\eta\in D^{(0)}}K_m(\kappa(\eta);\Z/N),
\]
using the identifications of \eqref{eq:regular-cartan}.

The unique generic point of $\Spec A$ generalizing
$\mathfrak a_i$ has residue field $\Frac(A_{\mathfrak a_i})$.
For a tuple of generic classes, the restriction notation
$|_{\Frac(A_{\mathfrak a_i})}$ means projection to this
summand. The DVR residue
\[
 \partial_{A_{\mathfrak a_i}}:
 K_m(\Frac(A_{\mathfrak a_i});\Z/N)
 \longrightarrow K_{m-1}(L_i;\Z/N)
\]
is defined by the commutative square
\[
\begin{tikzcd}[column sep=large]
 K_m(\Frac(A_{\mathfrak a_i});\Z/N)
   \ar[r,"\operatorname{Cartan}"]
   \ar[d,"\partial_{A_{\mathfrak a_i}}"'] &
 G_m(\Frac(A_{\mathfrak a_i});\Z/N)\ar[d,"\partial^{A_{\mathfrak a_i}}_{\Spec L_i}"]\\
 K_{m-1}(L_i;\Z/N)\ar[r,"\operatorname{Cartan}"] &
 G_{m-1}(L_i;\Z/N).
\end{tikzcd}
\]
The right-hand map is the coherent connecting homomorphism
for $\Spec L_i\subset\Spec A_{\mathfrak a_i}$, and both
horizontal maps are isomorphisms.

\begin{lemma}[Normalization residues]\label{lem:normalization-residues}
For every $m\in\Z$ and every $\theta\in G_m(D;\Z/N)$,
\begin{equation}\label{eq:transfer-relation}
 \sum_{i=1}^s\Tr_{L_i/k}\left(
   \partial_{A_{\mathfrak a_i}}
     \bigl(\theta|_{\Frac(A_{\mathfrak a_i})}\bigr)\right)=0
 \quad\text{in }K_{m-1}(k;\Z/N).
\end{equation}
\end{lemma}

\begin{proof}
Apply \eqref{eq:coherent-localization} to $D$ at its closed point
and to $\Spec A$ at $\mathfrak a_1,\ldots,\mathfrak a_s$.
The latter set is the support of the full inverse image of
$\mathfrak m$ under the finite normalization. Its reduced
closed subscheme is $\Spec(\prod_iL_i)$.
D\'evissage identifies its $G$-theory with
$\bigoplus_iG(L_i)$. Finite pushforward from this support
to $\Spec k$ regards an $L_i$-vector space as a $k$-vector
space. Consequently it commutes with Cartan as follows:
\[
 \operatorname{Cartan}\circ\Tr_{L_i/k}
   =(\Spec L_i\longrightarrow\Spec k)_*\circ\operatorname{Cartan}.
\]
Finite pushforward and localization give the commutative
diagram
\[
\begin{tikzcd}[column sep=5em,row sep=large]
 G_m(A;\Z/N)\ar[r]\ar[d] &
 \displaystyle\bigoplus_{\eta\in D^{(0)}}G_m(\kappa(\eta);\Z/N)
   \ar[r,"\partial^A_{\Spec(\prod_iL_i)}"]\ar[d,equal] &
 \displaystyle\bigoplus_iG_{m-1}(L_i;\Z/N)
   \ar[d,"\sum_i(\Spec L_i\to\Spec k)_*"]\\
 G_m(D;\Z/N)\ar[r] &
 \displaystyle\bigoplus_{\eta\in D^{(0)}}G_m(\kappa(\eta);\Z/N)
   \ar[r,"\partial^D_{\Spec k}"] & G_{m-1}(k;\Z/N).
\end{tikzcd}
\]
Both rows are segments of the coherent localization
sequences \cite[V.4.1, V.6.11]{Weibel}.
Localization at each $\mathfrak a_i$ identifies the $i$th
component of $\partial^A_{\Spec(\prod_iL_i)}$ with
$\partial^{A_{\mathfrak a_i}}_{\Spec L_i}$ after projection
to $G_m(\Frac(A_{\mathfrak a_i});\Z/N)$.
The preceding Cartan square for the DVR $A_{\mathfrak a_i}$
and compatibility of Cartan with the finite pushforwards
therefore give
\[
 \begin{aligned}
 &\operatorname{Cartan}\left(
   \sum_i\Tr_{L_i/k}\left(
     \partial_{A_{\mathfrak a_i}}
       \bigl(\theta|_{\Frac(A_{\mathfrak a_i})}\bigr)\right)\right)\\
 &\qquad=\partial^D_{\Spec k}
   \bigl((\operatorname{Cartan}(\theta|_{\kappa(\eta)}))_{
       \eta\in D^{(0)}}\bigr)\\
 &\qquad=0.
 \end{aligned}
\]
The last equality is exactness of the bottom row. The
Cartan map for $k$ is an isomorphism, which proves
\eqref{eq:transfer-relation}.
\end{proof}

\subsection{Cancellation of one normalization residue}

\begin{lemma}\label{lem:residue-correction}
Suppose that $|k|>s$.
Choose regular parameters $x,y$ of $R$ with $xA=\mathfrak mA$
by \Cref{lem:parameter-normalization}.
For each $j$, choose the finite free DVR $H_j$ over $R/(x)$
with uniformizer $y$ and residue field $L_j$ supplied by
\Cref{lem:lift-residue-dvr}.
Choose the finite $R$-algebra $B$ and global nonzerodivisors
$h,v\in B$ of \Cref{lem:joint-surface}; thus
\[
 B/hB\simeq A,\qquad
 B/vB\simeq\prod_{j=1}^sH_j,\qquad
 B/(h,v)\simeq\prod_{j=1}^sL_j.
\]
These are $R$-algebra isomorphisms compatible with the
residue maps. For
$z_j=\ker(B\longrightarrow L_j)$, the local ring $B_{z_j}$
is regular of dimension two with parameters $h,v$.
At every other maximal ideal of $B$, both $h$ and $v$ are units.
Let $U=\Spec R\setminus(D\cup V(x))$.

For $m\in\mathbf N^*$, $1\leq i\leq s$, and
$b\in K_{m-1}(L_i;\Z/N)$, there exists
$\varepsilon_i\in K_{m+1}(U;\Z/N)$ with the following
property. Let
\[
 \partial^R_{D\cup V(x)}:
 G_{m+1}(U;\Z/N)\longrightarrow G_m(D\cup V(x);\Z/N)
\]
be the coherent localization boundary, and let
\[
 \alpha_i\in\bigoplus_{\eta\in D^{(0)}}K_m(\kappa(\eta);\Z/N),
 \qquad
 \beta_i\in K_m(\Frac(R/(x));\Z/N)
\]
be the generic restrictions of
$\partial^R_{D\cup V(x)}\operatorname{Cartan}(\varepsilon_i)$
on $D$ and $V(x)$, respectively.
For the residue
\[
 \partial_{R/(x)}:
 K_m(\Frac(R/(x));\Z/N)\longrightarrow K_{m-1}(k;\Z/N)
\]
of the DVR $R/(x)$, one has
\[
 \partial_{A_{\mathfrak a_j}}
   \bigl(\alpha_i|_{\Frac(A_{\mathfrak a_j})}\bigr)
 =\begin{cases}b,&j=i,\\0,&j\ne i,\end{cases}
 \qquad
 \partial_{R/(x)}\beta_i=-\Tr_{L_i/k}(b).
\]
\end{lemma}

\begin{proof}
The element $x$ is a nonzerodivisor on $A$ by
\Cref{lem:parameter-normalization}.
Thus $x\notin\mathfrak p$ for every height-one prime
$\mathfrak p$ such that $V(\mathfrak p)$ is an irreducible
component of $D$.
The regular local ring $R$ is factorial
\cite[\stackstag{0AG0}]{Stacks}. The radical ideal of $D$
is therefore generated by a product $g$ of generators of
its distinct height-one primes, and
$U=\Spec R[1/(gx)]$.
Since $R/(x)$ is a DVR, $x$ generates a prime ideal.
The product $gx$ has no repeated prime factor, so
$(g)\cap(x)=(gx)$ and
$D\cup V(x)=\Spec(R/(gx))$ is reduced.

\smallskip
\noindent\emph{A transverse curve with the prescribed coefficient.}
Apply \Cref{lem:coefficient-curve} at $z_i$, with $q=m-1$.
It gives a nonzerodivisor $e_i\in B$ and a class
\[
 b'_i\in K_{m-1}(B/e_iB;\Z/N),\qquad b'_i|_{L_i}=b,
\]
such that $B/e_iB$ is a DVR with maximal ideal $z_i/e_iB$,
\[
 e_i\equiv h-v\pmod{z_i^2B_{z_i}},
\]
and $e_i$ is a unit at every maximal ideal of $B$ other
than $z_i$.
By \Cref{prop:cartier-vanishing}, the closed pushforward
of $\operatorname{Cartan}(b'_i)$ to $G_{m-1}(B;\Z/N)$
is zero. For the localization boundary
\[
 \partial^B_{V(e_i)}:G_m(B[1/e_i];\Z/N)
       \longrightarrow G_{m-1}(B/e_iB;\Z/N),
\]
exactness therefore supplies
\[
 \gamma_i\in G_m(B[1/e_i];\Z/N),\qquad
 \partial^B_{V(e_i)}\gamma_i=\operatorname{Cartan}(b'_i).
\]

The local ring $B/e_iB$ is canonically
$B_{z_i}/e_iB_{z_i}$, since its only maximal ideal is
$z_i/e_iB$.
The vectors $h+z_i^2B_{z_i}$ and $v+z_i^2B_{z_i}$ form a
basis of $z_iB_{z_i}/z_i^2B_{z_i}$.
Its quotient by the line generated by the class of $e_i$
is the cotangent space
\[
 \frac{z_iB_{z_i}}{e_iB_{z_i}+z_i^2B_{z_i}}
 \simeq
 \frac{z_iB_{z_i}/z_i^2B_{z_i}}
      {L_i\cdot(h-v+z_i^2B_{z_i})}.
\]
The images of $h$ and $v$ in this quotient are equal and
nonzero. Nakayama's lemma \cite[\stackstag{00DV}, (8)]{Stacks}
gives
\[
 h(B/e_iB)=v(B/e_iB)=z_i(B/e_iB).
\]
Thus their images are uniformizers of $B/e_iB$, and
$h/v\in(B/e_iB)^\times$.
By \Cref{lem:semilocal-facts}\textup{(i)}, choose
$u_i\in B^\times$ with image $h/v$ in $B/e_iB$.
Then
\[
 h/(u_iv)\in B[1/(hv)]^\times,\qquad
 (h/(u_iv))|_{(B/e_iB)[1/(hv)]}=1.
\]

\smallskip
\noindent\emph{Extension across the transverse curve.}
For every $q\in\Z$, the localization boundary is
\[
 \partial^{B[1/(hv)]}_{V(e_i)}:
 G_{q+1}(B[1/(e_ihv)];\Z/N)
 \longrightarrow G_q((B/e_iB)[1/(hv)];\Z/N).
\]
Flat restriction of the preceding localization sequence
identifies
\[
 \partial^{B[1/(hv)]}_{V(e_i)}
    (\gamma_i|_{B[1/(e_ihv)]})
 =\operatorname{Cartan}(b'_i|_{(B/e_iB)[1/(hv)]}),
\]
with $q=m-1$.
The integral degree-one class $[h/(u_iv)]$, together with
\eqref{eq:action-on-support} and \eqref{eq:module-boundary}, gives
\[
\begin{aligned}
 &\partial^{B[1/(hv)]}_{V(e_i)}
    \bigl([h/(u_iv)]\cdot\gamma_i|_{B[1/(e_ihv)]}\bigr)\\
 &\quad=-[(h/(u_iv))|_{(B/e_iB)[1/(hv)]}]\cdot
         \operatorname{Cartan}(b'_i|_{(B/e_iB)[1/(hv)]})\\
 &\quad=-[1]\cdot
         \operatorname{Cartan}(b'_i|_{(B/e_iB)[1/(hv)]})=0.
\end{aligned}
\]
Since $[1]=0$ in the integral $K_1$-group, exactness supplies
\[
 \widehat\varepsilon_i\in G_{m+1}(B[1/(hv)];\Z/N),
 \qquad
 \widehat\varepsilon_i|_{B[1/(e_ihv)]}
   =[h/(u_iv)]\cdot\gamma_i|_{B[1/(e_ihv)]}.
\]

\smallskip
\noindent\emph{Restrictions to the generic points.}
Every generic point $\xi$ of $V(hv)$ belongs to exactly one
of $V(h)\simeq\Spec A$ and
$V(v)\simeq\coprod_j\Spec H_j$, since their intersection
is the set of closed points $z_1,\ldots,z_s$.
The local ring $B_\xi$ is a DVR: it is a localization of
one of the regular local rings $B_{z_j}$, and its maximal
ideal is generated by $h$ or $v$, respectively.
The element $e_i$ is invertible in $B_\xi$.
Choose $j$ such that $\xi$ generalizes $z_j$.
If $j=i$, the pairs $h,e_i$ and $v,e_i$ are regular systems
of parameters of $B_{z_i}$; hence $e_i$ belongs to neither
$hB_{z_i}$ nor $vB_{z_i}$.
If $j\ne i$, the element $e_i$ is already a unit in $B_{z_j}$.
In both cases it is a unit in $B_\xi$.

For such a point $\xi$, the notation
$\gamma_i|_{\kappa(\xi)}\in K_m(\kappa(\xi);\Z/N)$
means the image of $\gamma_i$ under the following composite:
\[
\begin{tikzcd}[column sep=large]
 G_m(B[1/e_i];\Z/N)\ar[r] &
 G_m(B_\xi;\Z/N)
   \ar[d,"-\otimes_{B_\xi}^{\mathbf L}\kappa(\xi)"]\\
 K_m(\kappa(\xi);\Z/N) &
 G_m(\kappa(\xi);\Z/N)
   \ar[l,"\operatorname{Cartan}^{-1}"]
\end{tikzcd}
\]
The first arrow is localization, and the right-hand arrow
is defined because the residue field has a two-term free
resolution over the DVR $B_\xi$.
For a generic point of $V(h)$ we identify $\kappa(\xi)$
with its corresponding field $\kappa(\eta)$ for
$\eta\in D^{(0)}$; for the generic point of
$\Spec H_j$ it is $\Frac H_j$.

Let $\partial^B_{V(hv)}$ be the coherent boundary for
$V(hv)\subset\Spec B$, and let $\partial_{B_\xi}$ be
the residue of the DVR $B_\xi$. Naturality of \eqref{eq:coherent-localization}
for $\Spec B_\xi\to\Spec B$ gives the square
\[
\begin{tikzcd}[column sep=large]
 G_{m+1}(B[1/(hv)];\Z/N)
   \ar[r,"\partial^B_{V(hv)}"]\ar[d] &
 G_m(V(hv);\Z/N)\ar[d]\\
 K_{m+1}(\Frac B_\xi;\Z/N)
   \ar[r,"\partial_{B_\xi}"] &
 K_m(\kappa(\xi);\Z/N).
\end{tikzcd}
\]
The vertical arrows are localization followed by inverse
Cartan. On the lower open term, the restriction of
$\widehat\varepsilon_i$ is the product of $[h/(u_iv)]$
with the generic restriction of
$\operatorname{Cartan}^{-1}(\gamma_i|_{B_\xi})$.
Thus \eqref{eq:unit-residue} gives
\[
 \bigl(\partial^B_{V(hv)}\widehat\varepsilon_i\bigr)
       |_{\kappa(\xi)}
 =\operatorname{ord}_{B_\xi}(h/(u_iv))\,
       \gamma_i|_{\kappa(\xi)}.
\]
At a generic point of $V(h)$, the elements $u_i,v$ are
units and $h$ is a uniformizer, so this valuation is one.
At a generic point of $V(v)$, the elements $u_i,h$ are
units and $v$ is a uniformizer, so the valuation is minus
one. Consequently
\[
 \begin{aligned}
 \bigl(\partial^B_{V(hv)}\widehat\varepsilon_i\bigr)
       |_{\kappa(\eta)}
   &=\gamma_i|_{\kappa(\eta)}
       &&(\eta\in D^{(0)}),\\
 \bigl(\partial^B_{V(hv)}\widehat\varepsilon_i\bigr)
       |_{\Frac H_j}
   &=-\gamma_i|_{\Frac H_j}
       &&(1\leq j\leq s).
 \end{aligned}
\]

For each $j$, let
\[
 \partial_{H_j}:K_m(\Frac H_j;\Z/N)
        \longrightarrow K_{m-1}(L_j;\Z/N)
\]
be the residue of the DVR $H_j$.
Restrict $\partial^B_{V(e_i)}\gamma_i=\operatorname{Cartan}(b'_i)$
to $B_{z_i}$. Applying \Cref{lem:transverse-residues}
first to $h,e_i$ and then to $v,e_i$, and using
$b'_i|_{L_i}=b$, gives
\[
 \partial_{A_{\mathfrak a_i}}
   \bigl(\gamma_i|_{\Frac(A_{\mathfrak a_i})}\bigr)=b,
 \qquad
 \partial_{H_i}\bigl(\gamma_i|_{\Frac H_i}\bigr)=b.
\]
For $j\ne i$, the element $e_i$ is a unit in $B_{z_j}$.
The isomorphisms of the statement induce
$B_{z_j}/hB_{z_j}\simeq A_{\mathfrak a_j}$ and
$B_{z_j}/vB_{z_j}\simeq H_j$.
Localization and the two derived pullbacks are the maps
\[
 \begin{aligned}
 G_m(B[1/e_i];\Z/N)&\longrightarrow G_m(B_{z_j};\Z/N),\\
 G_m(B_{z_j};\Z/N)
   &\xrightarrow{-\otimes_{B_{z_j}}^{\mathbf L}A_{\mathfrak a_j}}
       G_m(A_{\mathfrak a_j};\Z/N),\\
 G_m(B_{z_j};\Z/N)
   &\xrightarrow{-\otimes_{B_{z_j}}^{\mathbf L}H_j}
       G_m(H_j;\Z/N).
 \end{aligned}
\]
The two quotient modules have two-term free resolutions
because $h,v$ are regular parameters of $B_{z_j}$.
Associativity of derived tensor product identifies the
generic restrictions of these two images of $\gamma_i$
with $\gamma_i|_{\Frac(A_{\mathfrak a_j})}$ and
$\gamma_i|_{\Frac H_j}$, respectively.
Each of the following localization composites is zero:
\[
\begin{aligned}
 G_m(A_{\mathfrak a_j};\Z/N)&\longrightarrow
 K_m(\Frac(A_{\mathfrak a_j});\Z/N)
 \xrightarrow{\partial_{A_{\mathfrak a_j}}}K_{m-1}(L_j;\Z/N),\\
 G_m(H_j;\Z/N)&\longrightarrow K_m(\Frac H_j;\Z/N)
 \xrightarrow{\partial_{H_j}}K_{m-1}(L_j;\Z/N).
\end{aligned}
\]
The first arrows are generic restriction followed by
inverse Cartan. It follows that
\[
 \partial_{A_{\mathfrak a_j}}
   \bigl(\gamma_i|_{\Frac(A_{\mathfrak a_j})}\bigr)=0,
 \qquad
 \partial_{H_j}\bigl(\gamma_i|_{\Frac H_j}\bigr)=0
 \quad(j\ne i).
\]

\smallskip
\noindent\emph{Finite pushforward.}
Let $f:\Spec B\to\Spec R$ be the finite morphism.
The element $g$ defining $D$ maps to zero in $A=B/hB$,
and $x$ maps to zero in $B/vB=\prod_jH_j$.
Hence
\[
 g\in hB,\qquad x\in vB,\qquad gx\in hvB.
\]
This gives a closed immersion
$V(hv)\hookrightarrow f^{-1}(D\cup V(x))$ and an open
immersion $f^{-1}(U)\hookrightarrow\Spec B[1/(hv)]$.
Inclusion of the closed supports, followed by finite
pushforward, gives the commutative diagram of connecting
homomorphisms
\[
\begin{tikzcd}[column sep=large,row sep=large]
 G_{m+1}(B[1/(hv)];\Z/N)
   \ar[r,"\partial^B_{V(hv)}"]\ar[d] &
 G_m(V(hv);\Z/N)\ar[d]\\
 G_{m+1}(f^{-1}(U);\Z/N)
   \ar[r,"\partial^B_{f^{-1}(D\cup V(x))}"]
   \ar[d,"(f|_{f^{-1}(U)})_*"'] &
 G_m(f^{-1}(D\cup V(x));\Z/N)\ar[d,"f_*"]\\
 G_{m+1}(U;\Z/N)\ar[r,"\partial^R_{D\cup V(x)}"] &
 G_m(D\cup V(x);\Z/N).
\end{tikzcd}
\]
The three horizontal arrows are the coherent boundaries
for $V(hv)\subset\Spec B$,
$f^{-1}(D\cup V(x))\subset\Spec B$, and
$D\cup V(x)\subset\Spec R$, respectively.
The upper left arrow is restriction to the smaller open;
the upper right arrow is pushforward along the displayed
closed immersion. The lower vertical arrows are the exact
restriction-of-scalars functors for the finite maps on
the open and the full inverse-image support, respectively.
In particular, the right-hand composite is pushforward
along the finite map $V(hv)\to D\cup V(x)$.
Since $U$ is regular, define
\[
 \varepsilon_i=
 \operatorname{Cartan}^{-1}\left(
   (f|_{f^{-1}(U)})_*
      (\widehat\varepsilon_i|_{f^{-1}(U)})\right)
 \quad\text{in }K_{m+1}(U;\Z/N).
\]
The diagram proves
\[
 \partial^R_{D\cup V(x)}\operatorname{Cartan}(\varepsilon_i)
   =(V(hv)\longrightarrow D\cup V(x))_*
      (\partial^B_{V(hv)}\widehat\varepsilon_i).
\]
The image in $G_m(f^{-1}(D\cup V(x));\Z/N)$ restricts
to zero on $f^{-1}(D\cup V(x))\setminus V(hv)$: the composite
\[
\begin{aligned}
 G_m(V(hv);\Z/N)&\longrightarrow
 G_m(f^{-1}(D\cup V(x));\Z/N)\\
 &\longrightarrow
 G_m(f^{-1}(D\cup V(x))\setminus V(hv);\Z/N)
\end{aligned}
\]
is zero, because its composite functor on coherent modules
is zero. In particular, the generic restriction is zero at every
generic point of $f^{-1}(D\cup V(x))$ outside $V(hv)$.

We compute the generic restrictions of $\partial^R_{D\cup V(x)}\operatorname{Cartan}(\varepsilon_i)$.
For a generic point $\lambda$ of
$D\cup V(x)$, the map
$\Spec\kappa(\lambda)\to D\cup V(x)$ is flat: it is
localization at a minimal prime of the reduced curve.
Flat restriction commutes with finite pushforward, giving
the commutative square of integral spectra
\[
\begin{tikzcd}[column sep=large,row sep=large]
 G(V(hv))\ar[r]\ar[d] &
 G(D\cup V(x))\ar[d]\\
 G(V(hv)\times_{D\cup V(x)}\Spec\kappa(\lambda))
   \ar[r] &
 G(\kappa(\lambda)).
\end{tikzcd}
\]
Its horizontal maps are finite pushforwards, and its vertical
maps are flat restrictions. On a
coherent module the two composites are restriction of
scalars followed by localization, and localization followed
by restriction of scalars; these are naturally isomorphic.
Equivalently, this is the flat case of
\cite[Proposition~3.18]{TT}.
Smashing with $\mathbb S/N$ and taking $\pi_m$ gives the
same square with finite coefficients.

If $\lambda\in D^{(0)}$, then $x$ is nonzero in
$\kappa(\lambda)$. Since $x\in vB$, the element $v$ is
invertible on the fiber. Its equation $hv=0$ therefore
reduces to $h=0$, giving
\[
 \begin{aligned}
 (B/(hv))\otimes_{R/(gx)}\kappa(\lambda)
   &\simeq A\otimes_{R/(g)}\kappa(\lambda)\\
   &\simeq\kappa(\lambda).
 \end{aligned}
\]
The last isomorphism is the generic-field identification
for the normalization of $D$.
If $\lambda$ is the generic point of $V(x)$, then $g$
is nonzero in $\kappa(\lambda)$, since $V(x)$ is not a
component of $D$. Since $g\in hB$, the element $h$ is
invertible on the fiber. Its equation reduces to $v=0$,
and
\[
 \begin{aligned}
 (B/(hv))\otimes_{R/(gx)}\Frac(R/(x))
   &\simeq\Bigl(\prod_{j=1}^sH_j\Bigr)
             \otimes_{R/(x)}\Frac(R/(x))\\
   &\simeq\prod_{j=1}^s\Frac H_j.
 \end{aligned}
\]
The map $R/(x)\to H_j$ is injective: a nonzero kernel
would contain a power of $y$, whereas $y$ is a
nonzero uniformizer in the domain $H_j$.
Here $H_j\otimes_{R/(x)}\Frac(R/(x))=H_j[1/y]=\Frac H_j$,
because $y$ is a uniformizer in both DVRs.
Thus the generic restriction square and the previously
computed boundary classes give
\[
 \alpha_i=
   \bigl(\gamma_i|_{\kappa(\eta)}\bigr)_{\eta\in D^{(0)}},
 \qquad
 \beta_i=-\sum_{j=1}^s
   \Tr_{\Frac H_j/\Frac(R/(x))}
       \bigl(\gamma_i|_{\Frac H_j}\bigr).
\]
All identifications of field $G$-groups with field
$K$-groups here use inverse Cartan.

The inverse image of the closed point under
$\coprod_j\Spec H_j\to\Spec(R/(x))$ is
$\coprod_j\Spec L_j$, since $y$ is a uniformizer in
every $H_j$. Finite pushforward between the localization
sequences therefore gives
\[
\begin{tikzcd}[column sep=10em,row sep=large]
 \displaystyle\bigoplus_jK_m(\Frac H_j;\Z/N)
   \ar[r,"\sum_j\Tr_{\Frac H_j/\Frac(R/(x))}"]
   \ar[d,"(\partial_{H_j})_j"'] &
 K_m(\Frac(R/(x));\Z/N)\ar[d,"\partial_{R/(x)}"]\\
 \displaystyle\bigoplus_jK_{m-1}(L_j;\Z/N)
   \ar[r,"\sum_j\Tr_{L_j/k}"] &
 K_{m-1}(k;\Z/N).
\end{tikzcd}
\]
It follows that
\[
 \partial_{R/(x)}\beta_i
 =-\sum_{j=1}^s\Tr_{L_j/k}
       \left(\partial_{H_j}
         \bigl(\gamma_i|_{\Frac H_j}\bigr)\right)
 =-\Tr_{L_i/k}(b).
\]
The residues on $A$ have the asserted values by the same
generic identification and the computation above.
\end{proof}

\subsection{Vanishing for curves and generic injectivity}

\begin{proposition}\label{prop:curve-vanishing}
Let $(R,\mathfrak m,k)$ be a noetherian regular local ring of
dimension two. Let $N\geq2$ be invertible in $R$, and let
$D\subset\Spec R$ be a reduced closed curve with finite
normalization. Then the pushforward
\[
 G_m(D;\Z/N)\longrightarrow K_m(R;\Z/N)
\]
is zero for every $m\in\Z$.
\end{proposition}

\begin{proof}
Let $\Spec A\to D$ be the finite normalization.
The finite regular semilocal $R$-algebra $A$ has maximal
ideals $\mathfrak a_1,\ldots,\mathfrak a_s$; put
$L_i=A/\mathfrak a_i$. Each $A_{\mathfrak a_i}$ is a DVR,
and each $L_i$ is a finite extension of $k$.
We first assume $m\in\mathbf N^*$ and $|k|>s$.
Choose $x,y$, the finite free DVRs $H_i$ over $R/(x)$,
and the finite $R$-algebra $B$ with global equations
$h,v$ as in \Cref{lem:residue-correction}; in particular,
\[
 B/hB\simeq A,\qquad B/vB\simeq\prod_iH_i,
 \qquad B/(h,v)\simeq\prod_iL_i.
\]
Let $f:\Spec B\to\Spec R$ be the finite structure map,
and let $U=\Spec R\setminus(D\cup V(x))$.
Use the coherent boundary
\[
 \partial^R_{D\cup V(x)}:G_{m+1}(U;\Z/N)
            \longrightarrow G_m(D\cup V(x);\Z/N).
\]

\smallskip
\noindent\emph{Cancellation of the residues.}
Fix $\theta\in G_m(D;\Z/N)$ and, for $1\leq i\leq s$,
let
\[
 b_i=\partial_{A_{\mathfrak a_i}}
       \bigl(\theta|_{\Frac(A_{\mathfrak a_i})}\bigr)
       \in K_{m-1}(L_i;\Z/N).
\]
By \Cref{lem:normalization-residues},
\[
 \sum_{i=1}^s\Tr_{L_i/k}(b_i)=0.
\]
For each $b_i$, choose $\varepsilon_i$ from
\Cref{lem:residue-correction}, and define
\begin{equation}\label{eq:corrected-curve-class}
 \begin{aligned}
 \theta'={}&(D\hookrightarrow D\cup V(x))_*\theta\\
 &-\sum_{i=1}^s\partial^R_{D\cup V(x)}
                     \operatorname{Cartan}(\varepsilon_i)
       \quad\text{in }G_m(D\cup V(x);\Z/N).
 \end{aligned}
\end{equation}
Exactness of \eqref{eq:coherent-localization} gives
\[
 (D\cup V(x)\hookrightarrow\Spec R)_*
       \partial^R_{D\cup V(x)}=0.
\]
Thus $\theta$ and $\theta'$ have the same image in
$G_m(R;\Z/N)$, and hence in $K_m(R;\Z/N)$ under inverse
Cartan.
The generic restrictions of $\theta'$ satisfy
\[
 \begin{aligned}
 \partial_{A_{\mathfrak a_i}}
   \bigl(\theta'|_{\Frac(A_{\mathfrak a_i})}\bigr)
      &=b_i-b_i=0,\\
 \partial_{R/(x)}
   \bigl(\theta'|_{\Frac(R/(x))}\bigr)
      &=\sum_{i=1}^s\Tr_{L_i/k}(b_i)=0.
 \end{aligned}
\]
For the second equality, the original class supported on
$D$ restricts to zero at the generic point of $V(x)$,
and the $i$th correction has residue $-\Tr_{L_i/k}(b_i)$
by \Cref{lem:residue-correction}.

The sequence \eqref{eq:coherent-localization}, applied to
$\Spec A$ and the DVR $R/(x)$, therefore gives classes
\[
 a\in G_m(A;\Z/N),\qquad c\in K_m(R/(x);\Z/N)
\]
satisfying
\[
 a|_{\kappa(\eta)}=\theta'|_{\kappa(\eta)}
    \quad(\eta\in D^{(0)}),\qquad
 c|_{\Frac(R/(x))}=\theta'|_{\Frac(R/(x))}.
\]
The finite normalization induces the identity on the
fields $\kappa(\eta)$, while the closed immersion of
$V(x)$ induces the identity on $\Frac(R/(x))$.
Their other generic contributions are zero, since the
corresponding supports have disjoint generic points.
Consequently, for every generic point $\lambda$ of
$D\cup V(x)$,
\[
 \left(
  \theta'-(\Spec A\longrightarrow D\cup V(x))_*a
   -(V(x)\hookrightarrow D\cup V(x))_*\operatorname{Cartan}(c)
 \right)\big|_{\kappa(\lambda)}=0.
\]
The sequence \eqref{eq:coherent-localization}, applied at the
closed point of the reduced local curve $D\cup V(x)$, gives
the exact sequence
\[
 G_m(k;\Z/N)\longrightarrow G_m(D\cup V(x);\Z/N)
 \longrightarrow
 \bigoplus_{\lambda\in(D\cup V(x))^{(0)}}
                   K_m(\kappa(\lambda);\Z/N),
\]
where $(D\cup V(x))^{(0)}$ is its set of generic points.
Hence there is $\zeta\in K_m(k;\Z/N)$ such that
\begin{equation}\label{eq:remaining-curve-classes}
 \begin{aligned}
 &\theta'-(\Spec A\longrightarrow D\cup V(x))_*a\\
 &\quad-(V(x)\hookrightarrow D\cup V(x))_*\operatorname{Cartan}(c)\\
 &\hspace{3em}=(\Spec k\hookrightarrow D\cup V(x))_*
                         \operatorname{Cartan}(\zeta).
 \end{aligned}
\end{equation}

\smallskip
\noindent\emph{Vanishing of the remaining pushforwards.}
The factorization $\Spec A=V(h)\hookrightarrow\Spec B
\xrightarrow{f}\Spec R$ gives the commutative diagram
\[
\begin{tikzcd}[column sep=large,row sep=large]
 G_m(A;\Z/N)\ar[r,"0"]
    \ar[rr,bend right=20,"(\Spec A\to\Spec R)_*"'] &
 G_m(B;\Z/N)\ar[r,"f_*"] &
 G_m(R;\Z/N)\ar[d,"\operatorname{Cartan}^{-1}"]\\
 &&K_m(R;\Z/N).
\end{tikzcd}
\]
The first horizontal arrow is closed pushforward from
$V(h)$; it is zero by \Cref{prop:cartier-vanishing}, since
$A$ is regular and $B$ is semilocal.
\Cref{prop:cartier-vanishing}, applied to $x\in R$, gives
\[
 G_m(R/(x);\Z/N)\xrightarrow{\ (V(x)\hookrightarrow\Spec R)_*\ }
 G_m(R;\Z/N),\qquad (V(x)\hookrightarrow\Spec R)_*=0.
\]
The closed-point pushforward factors through this map in
the commutative diagram
\[
\begin{tikzcd}[column sep=large]
 G_m(k;\Z/N)\ar[r]\ar[dr,"(\Spec k\hookrightarrow\Spec R)_*"'] &
 G_m(R/(x);\Z/N)\ar[d,"0"]\\
 &G_m(R;\Z/N)\ar[r,"\operatorname{Cartan}^{-1}"] &
 K_m(R;\Z/N).
\end{tikzcd}
\]
The upper horizontal arrow regards a finite-dimensional
$k$-vector space as an $R/(x)$-module.
Thus the images of $a$, $\operatorname{Cartan}(c)$, and
$\operatorname{Cartan}(\zeta)$ in $G_m(R;\Z/N)$ vanish.
Pushing \eqref{eq:remaining-curve-classes} to $R$ gives
that the image of $\theta'$ is zero, and the equality of
its image with that of $\theta$ proves the assertion in
this case.

\smallskip
\noindent\emph{Finite residue fields.}
Suppose now that $k$ is finite.
Choose $d\in\mathbf N^*$ such that
\[
 d\equiv1\pmod{N\prod_i[L_i:k]},\qquad |k|^d>s,
\]
and let $k'/k$ be the extension of degree $d$.
Lift a monic irreducible polynomial defining $k'/k$ to a
monic polynomial over $R$, and let $R'$ be the quotient
of $R[T]$ by that polynomial.
The ring $R'$ is finite free of rank $d$ over $R$.
Its closed fiber is the field $k'$, so $R'$ is local.
The derivative of the defining polynomial is invertible
modulo its maximal ideal, because finite field extensions
are separable; it is therefore a unit in $R'$.
Thus $R'/R$ is \'etale. In particular, $R'$ is a regular
local ring of dimension two.

Let $D'=D\times_R R'$ and $A'=A\otimes_R R'$.
The curve $D'$ is reduced because it is \'etale over $D$.
The ring $A'$ is finite over $R'$ and regular because it is
\'etale over $A$.
Over the generic locus it agrees with $D'$.
It is therefore the normalization of $D'$.
For each $i$, the algebra $L_i\otimes_k k'$ is a field:
finite fields of relatively prime extension degrees are
linearly disjoint, and $\gcd(d,[L_i:k])=1$.
It follows that $A'$ has exactly $s$ closed points.
Since $|k'|>s$, the case already proved applies to
$D'\subset\Spec R'$.

Let $\rho:\Spec R'\to\Spec R$ be the finite \'etale
morphism, and let $\alpha\in K_m(R;\Z/N)$ be the image of
$\theta$.
Flat base change gives the commutative square
\[
\begin{tikzcd}[column sep=large]
 G_m(D;\Z/N)\ar[r]\ar[d] &
 K_m(R;\Z/N)\ar[d,"\rho^*"]\\
 G_m(D';\Z/N)\ar[r,"0"] & K_m(R';\Z/N).
\end{tikzcd}
\]
The horizontal arrows are closed pushforwards followed by
inverse Cartan, and the left vertical arrow is flat pullback.
The bottom arrow is zero by the case already proved; thus
$\rho^*\alpha=0$.
The projection formula \cite[Proposition~3.17]{TT} gives
\[
 0=\rho_*\rho^*\alpha=[R']\cdot\alpha=d\alpha,
\]
since the finite free $R$-module $R'$ has class $d$ in
$K_0(R)$.
As $\gcd(d,N)=1$, multiplication by $d$ is invertible on
$K_m(R;\Z/N)$ by \eqref{eq:coefficients}.
Hence $\alpha=0$.

\smallskip
\noindent\emph{Degree zero and negative degrees.}
The target $K_0(R;\Z/N)$ is $\Z/N$ by rank.
The image of every coherent module supported on $D$ has
rank zero. As $G_0(D;\Z/N)=G_0(D)/N$, the pushforward in
degree zero is zero.
For $m<0$ the source is zero by connectivity.
This completes the proof.
\end{proof}

\begin{corollary}\label{cor:generic-injectivity}
Let $R$ be a noetherian regular local ring of dimension two
whose reduced closed curves have finite normalization.
Then $K_n(R;\Z/N)\to K_n(\Frac R;\Z/N)$ is injective for every
natural number $N\geq2$ invertible in $R$ and every $n\in\Z$.
\end{corollary}

\begin{proof}
For $n\in\mathbf N^*$, let $\alpha$ have zero image in the fraction
field. The field is the filtered colimit of the rings
$R[1/f]$ with $0\ne f\in R$.
Continuity \cite[Theorem~7.2]{TT}, followed by smashing with
$\mathbb S/N$, gives one such $f$ on which $\alpha$ vanishes.
If $f$ is a unit, $\alpha$ is already zero.
Otherwise the reduced scheme $D=V(f)_{\mathrm{red}}$
is a closed curve: the minimal primes of a nonzero
principal ideal in the regular local domain $R$ have
height one.
The sequence \eqref{eq:coherent-localization}, with d\'evissage
for the reduction of $V(f)$, expresses
$\operatorname{Cartan}(\alpha)$ as the pushforward of a
class of $G_n(D;\Z/N)$.
Its normalization is finite by hypothesis.
\Cref{prop:curve-vanishing} gives $\alpha=0$.
In degree zero the map is the identity on ranks modulo
$N$, and in negative degrees both groups vanish.
\end{proof}

\section{The full Gersten complex}\label{sec:full-complex}

\begin{proof}[Proof of \Cref{thm:surface-gersten}]
Let $(R,\mathfrak m,k)$ be a regular local ring of dimension two
whose reduced closed curves have finite normalization, let
$F=\Frac R$, and let $N\geq2$ be a natural number invertible in $R$.
We prove exactness of \eqref{eq:main-gersten} for every $n\in\Z$
using the codimension filtration of coherent $R$-modules.

Let $\mathcal M^1(R)$ be the exact category of finitely
generated torsion $R$-modules, with its usual exact
sequences. We use its connective $K$-theory spectrum
$K^{\mathrm{cn}}(\mathcal M^1(R))$ and its cofiber of multiplication by
$N$, denoted $K^{\mathrm{cn}}(\mathcal M^1(R);\Z/N)$.

D\'evissage \cite[\S5, Theorem~4 and Corollary~1]{Quillen}
identifies the $K$-theory of the subcategory of finite-length
modules with $K(k)$.
The exact functor $M\mapsto(M_{\mathfrak p})_{\hgt\mathfrak p=1}$
induces an equivalence from the Serre quotient of
$\mathcal M^1(R)$ by its finite-length subcategory to the
finite-support direct sum of the categories of finite-length
$R_{\mathfrak p}$-modules, for $\hgt\mathfrak p=1$
\cite[\S7]{Quillen}.
Each such local category has $K$-theory
$K(\kappa(\mathfrak p))$ by the same d\'evissage result
\cite[\S5, Theorem~4 and Corollary~1]{Quillen}.
The direct sum has finite support: a finitely generated
torsion module has only finitely many height-one primes
in its support.
Quillen localization \cite[\S5, Theorem~5]{Quillen}
identifies the homotopy fibers in
nonnegative degrees. The relevant maps on integral degree-zero
groups are surjective. For the quotient by finite-length modules,
the map is
\[
 K_0^{\mathrm{cn}}(\mathcal M^1(R))
 \longrightarrow\bigoplus_{\hgt\mathfrak q=1}
             K_0(\kappa(\mathfrak q))
   =\bigoplus_{\hgt\mathfrak q=1}\Z.
\]
For each height-one prime $\mathfrak p$, the class of
$R/\mathfrak p$ maps to its corresponding basis vector, since
\[
 \operatorname{length}_{R_{\mathfrak q}}
       ((R/\mathfrak p)_{\mathfrak q})
 =\begin{cases}
 1,&\mathfrak q=\mathfrak p,\\
 0,&\mathfrak q\ne\mathfrak p
 \end{cases}
 \qquad(\hgt\mathfrak q=1).
\]
For the quotient by torsion modules, the rank maps identify
$K_0(R)\to K_0(F)$ with the identity of $\Z$.
The fibers of the corresponding maps of connective spectra
are consequently connective: their possible degree-minus-one
group is the cokernel of the displayed degree-zero map,
and all lower groups vanish.
Quillen localization \cite[\S5, Theorem~5]{Quillen}
therefore identifies the fibers as spectra,
so the integral sequences are also cofiber sequences.
All field spectra and $K(R)$ are connective by regularity.
Smashing with $\mathbb S/N$ gives
\begin{equation}\label{eq:coniveau-triangles}
\begin{aligned}
K(k;\Z/N)&\longrightarrow K^{\mathrm{cn}}(\mathcal M^1(R);\Z/N)
 \longrightarrow
 \bigoplus_{\hgt\mathfrak p=1}K(\kappa(\mathfrak p);\Z/N),\\
K^{\mathrm{cn}}(\mathcal M^1(R);\Z/N)&\longrightarrow K(R;\Z/N)
 \longrightarrow K(F;\Z/N).
\end{aligned}
\end{equation}
These are precisely the two steps of the codimension
filtration; see also \cite[V.9]{Weibel}.
The second uses regularity to identify the coherent
$G$-theory of $R$ with $K(R)$.

Choose any regular system of parameters $x,y$ of $R$.
Restriction of scalars gives the factorization
\begin{equation}\label{eq:closed-point-factorization}
 K(k;\Z/N)\longrightarrow G(R/(x);\Z/N)
 \longrightarrow K^{\mathrm{cn}}(\mathcal M^1(R);\Z/N).
\end{equation}
The first functor regards a finite-dimensional $k$-vector space
as a finite-length $R/(x)$-module; the second regards a finitely
generated $R/(x)$-module as a torsion $R$-module.
The first map is zero on every homotopy group by
\Cref{cor:point-in-dvr}, applied to the DVR $R/(x)$ and
its uniformizer $y$.
Thus the first map in the first sequence of
\eqref{eq:coniveau-triangles} is zero on all homotopy groups.
The long exact sequence gives, for every $n$,
\begin{equation}\label{eq:last-short-exact}
\begin{split}
0\longrightarrow
\pi_{n-1}K^{\mathrm{cn}}(\mathcal M^1(R);\Z/N)
\longrightarrow\bigoplus_{\hgt\mathfrak p=1}
K_{n-1}(\kappa(\mathfrak p);\Z/N)\\
\longrightarrow K_{n-2}(k;\Z/N)\longrightarrow0.
\end{split}
\end{equation}

By \Cref{cor:generic-injectivity}, generic restriction is
injective in both degrees $n$ and $n-1$.
The second sequence of \eqref{eq:coniveau-triangles}
therefore gives
\begin{equation}\label{eq:first-short-exact}
0\longrightarrow K_n(R;\Z/N)
\longrightarrow K_n(F;\Z/N)
\longrightarrow
\pi_{n-1}K^{\mathrm{cn}}(\mathcal M^1(R);\Z/N)\longrightarrow0.
\end{equation}
Splice \eqref{eq:first-short-exact} with
\eqref{eq:last-short-exact}.
The composite from $K_n(F;\Z/N)$ to the direct sum of
the height-one field groups is the localization boundary
followed by the projection to the first layer of the
codimension filtration, hence the first Gersten
differential. The last map in
\eqref{eq:last-short-exact} is its second differential.
The resulting exact sequence is
\eqref{eq:main-gersten}.
This argument applies to all integer degrees. In
degree zero it reads $0\to\Z/N\to\Z/N\to0$;
in negative degrees all its terms vanish.
\end{proof}

\begin{remark}\label{rem:explicit-differentials}
The first Gersten differential is the sum of the
localization residues for the DVRs $R_{\mathfrak p}$.
The second can be described using normalization.
For a height-one prime $\mathfrak p$, normalize
$R/\mathfrak p$ in $\kappa(\mathfrak p)$.
Its normalization is finite by hypothesis, and its
closed local rings are DVRs.
The component
$K_{n-1}(\kappa(\mathfrak p);\Z/N)\to K_{n-2}(k;\Z/N)$
is the sum of their residues followed by the finite
residue-field transfers to $k$.
Indeed, finite normalization induces the identity on
$\kappa(\mathfrak p)$. Finite pushforward and the functoriality
of \eqref{eq:coherent-localization} identify the boundary for
$R/\mathfrak p$ with the sum of the normalization residues
followed by their residue-field transfers.
\end{remark}

\begin{corollary}\label{cor:gersten-resolution}
Let $X$ be a noetherian regular scheme of dimension at most two.
Assume that, for every $y\in X$, the normalization of every
reduced closed curve in $\Spec\mathcal O_{X,y}$ is finite.
In particular, this condition holds if $X$ is Nagata.
Let $N\geq2$ be a natural number invertible on $X$.
For every $n\in\Z$, let $\mathcal K_n(-;\Z/N)$ be the Zariski
sheaf associated to $U\mapsto K_n(U;\Z/N)$.
For a point $x\in X$, write $i_x:\Spec\kappa(x)\to X$
for the canonical morphism, and let $X^{(p)}$ denote
the points of codimension $p$.
In the direct images below, each group $K_j(\kappa(x);\Z/N)$
is regarded as the constant sheaf on $\Spec\kappa(x)$.
The Gersten sheaf complex
\begin{equation}\label{eq:sheaf-resolution}
\begin{split}
0\longrightarrow\mathcal K_n(-;\Z/N)
\longrightarrow
\bigoplus_{x\in X^{(0)}}(i_x)_*K_n(\kappa(x);\Z/N)
\longrightarrow
\bigoplus_{x\in X^{(1)}}(i_x)_*K_{n-1}(\kappa(x);\Z/N)\\
\longrightarrow
\bigoplus_{x\in X^{(2)}}(i_x)_*K_{n-2}(\kappa(x);\Z/N)
\longrightarrow0
\end{split}
\end{equation}
is a flasque resolution. Its augmentation is generic restriction,
and its other arrows are the localization differentials of the
codimension filtration.
\end{corollary}

\begin{proof}
If $X$ is Nagata, its local rings and their quotient rings
are Nagata, so the stated normalization condition holds
\cite[\stackstag{032U}, \stackstag{032T}, \stackstag{035S}]{Stacks}.
Fix $y\in X$.
Continuity \cite[Theorem~7.2]{TT} identifies the stalk at $y$ of
$\mathcal K_n(-;\Z/N)$ with
$K_n(\mathcal O_{X,y};\Z/N)$.
The stalk of each of the remaining terms is the direct
sum over its indicated points generalizing $y$.
These are precisely the points of the corresponding
codimension in $\Spec\mathcal O_{X,y}$.
Compatibility of localization with restriction
identifies the stalk complex with the Gersten complex
of this regular local ring.
For dimension two it is exact by
\Cref{thm:surface-gersten}; for dimension one it is
exact by \Cref{cor:point-in-dvr}; in dimension zero
it is the identity on the $K$-theory of a field.
The sheaf complex is therefore exact at every stalk.

Each direct image $(i_x)_*K_j(\kappa(x);\Z/N)$ has the
given group on an open containing $x$ and zero otherwise,
and is flasque. Their displayed direct sums are also
flasque on the noetherian scheme $X$.
More explicitly, a section of such a sum on an open
has finite support: sections are locally finite sums,
and the open is quasi-compact. Each finite list of
components on a smaller open extends to a larger
open by the same values and zero in the remaining
components. Thus every restriction map is surjective.
This proves the assertion.
\end{proof}

\begin{remark}[Passage to a henselization]\label{rem:henselization}
The map to a henselization can kill finite-coefficient classes.
For example, let $V=\mathbf Q[t]_{(t)}$ and let $V^h$ be its
henselization. Since $K_0(V)=\Z$ and $K_1(V)=V^\times$,
\eqref{eq:coefficients} gives a canonical isomorphism
\[
 K_1(V;\Z/2)\simeq V^\times/(V^\times)^2.
\]
The element $1+t$ is a unit of $V$, since its image modulo
$t$ is $1$. In the DVR $\mathbf Q[t]_{(t+1)}$, however,
$t+1$ generates the maximal ideal. Thus
\[
\begin{aligned}
 \operatorname{ord}_{\mathbf Q[t]_{(t+1)}}(1+t)&=1,\\
 \operatorname{ord}_{\mathbf Q[t]_{(t+1)}}(r^2)
   &=2\operatorname{ord}_{\mathbf Q[t]_{(t+1)}}(r)\in2\mathbf Z
       \qquad\bigl(r\in\mathbf Q(t)^\times\bigr).
\end{aligned}
\]
Hence $1+t$ is not a square in $\mathbf Q(t)$, and its class
in $K_1(V;\Z/2)$ is nonzero.
On the other hand, $T^2-(1+t)$ reduces modulo $t$ to
$T^2-1$, whose derivative at the root $1$ is
$2\in\mathbf Q^\times$. The defining lifting property of the
henselian ring $V^h$ gives
\[
 u\in(V^h)^\times,\qquad u\equiv1\pmod{tV^h},
 \qquad u^2=1+t;
\]
see \cite[\stackstag{04GF}]{Stacks}.
The class of $1+t$ consequently maps to zero in
$K_1(V^h;\Z/2)$.
Thus $K_1(V;\Z/2)\to K_1(V^h;\Z/2)$ has a nonzero kernel.
\end{remark}

\Needspace{11\baselineskip}
\begin{remark}[A nonhenselian ramified surface]\label{rem:nonhenselian-cusp}
The ring
\[
 R=\bigl(\Z[x,y]/(3+x^2-y^3)\bigr)_{(3,x,y)}
\]
is an excellent regular local ring of dimension two, of mixed
characteristic $(0,3)$, with maximal ideal $\mathfrak m=(x,y)R$.
It is nonhenselian and receives no regular local homomorphism
from a DVR. In particular, \cref{thm:surface-gersten} applies
for every natural number $N\geq2$ prime to $3$.
\end{remark}

\begin{proof}
The ring $\Z[x,y]_{(3,x,y)}$ is regular local of dimension three.
Its maximal ideal has the minimal generating set
$3+x^2-y^3,x,y$, because
$3=(3+x^2-y^3)-x^2+y^3$.
Quotienting by the first regular parameter gives a regular local
ring of dimension two with maximal ideal $(x,y)R$ and residue
field $\mathbf F_3$ \cite[\stackstag{00NQ}]{Stacks}.
Excellence follows from excellence of $\Z$ and its stability
under finite-type extensions and localization
\cite[\stackstag{07QW}, \stackstag{07QU}]{Stacks}.

The polynomial $x^2-y^3$ is irreducible in
$\mathbf F_3(y)[x]$: the $y$-adic valuation of $y^3$ is three,
whereas that of a square is even.
Since $x^2-y^3$ is monic in $x$, division by it shows that
$\mathbf F_3[x,y]/(x^2-y^3)$ is free over $\mathbf F_3[y]$
with basis $1,x$. Thus the natural map
\[
 \mathbf F_3[x,y]/(x^2-y^3)
 \longrightarrow \mathbf F_3(y)[x]/(x^2-y^3)
\]
is injective. Its target is a field by the irreducibility just
proved. Hence the following quotient is a one-dimensional local
domain:
\[
 R/3R\simeq
 \bigl(\mathbf F_3[x,y]/(x^2-y^3)\bigr)_{(x,y)}.
\]
Its cotangent space has the basis given by the images of $x,y$,
since $x^2-y^3\in(x,y)^2$. Its dimension is two, so $R/3R$
is singular. The equality $\dim(R/3R)=1<\dim R$ shows that
$3\ne0$ in $R$. Since $R$ is a domain with residue field
of characteristic $3$, its characteristic is $0$ or $3$;
the inequality $3\ne0$ excludes the latter.
Thus $R$ has mixed characteristic $(0,3)$, and
$3=y^3-x^2\in\mathfrak m^2$.

We prove nonhenselianity using $T^2-(1+x)\in R[T]$.
Modulo $\mathfrak m$, this polynomial has the root $1$, where
its derivative is $2\in\mathbf F_3^\times$.
Consider the one-dimensional $\mathbf Q$-algebra
\[
 C=\mathbf Q[x,y]/(3+x^2-y^3).
\]
Division by $3+x^2-y^3$, which is monic in $x$, shows that
$\Z[x,y]/(3+x^2-y^3)$ and $C$ are free with basis $1,x$
over $\Z[y]$ and $\mathbf Q[y]$, respectively. Hence the
natural localization maps give injections
\[
 \Z[x,y]/(3+x^2-y^3)
 \hookrightarrow C
 \hookrightarrow\mathbf Q(y)[x]/(3+x^2-y^3).
\]
The rightmost ring is a field: $y^3-3$ cannot be a square
in $\mathbf Q(y)$, since for nonzero $a,b\in\mathbf Q[y]$
the equation $a^2=(y^3-3)b^2$ would give
$2\deg a=3+2\deg b$.
Thus $\Z[x,y]/(3+x^2-y^3)$ is a domain. Both $R$ and $C$
are localizations of this domain, so $\Frac C=\Frac R$.
Moreover,
\[
 C/(x+1)C\simeq\mathbf Q[y]/(y^3-4)
\]
is a field. Indeed, a root $r\in\mathbf Q$ of this cubic
would give $3\operatorname{ord}_2(r)=2$, where
$\operatorname{ord}_2$ is the normalized $2$-adic valuation
on $\mathbf Q^\times$, which takes integer values.
Consequently $C_{(x+1)}$ is a one-dimensional noetherian local
domain with maximal ideal generated by $1+x$.
It is a DVR with uniformizer $1+x$
\cite[\stackstag{00PD}]{Stacks}, so
\[
 \operatorname{ord}_{C_{(x+1)}}(1+x)=1,
 \qquad
 \operatorname{ord}_{C_{(x+1)}}(a^2)
     =2\operatorname{ord}_{C_{(x+1)}}(a)\in2\mathbf Z
     \quad(a\in(\Frac R)^\times).
\]
Thus $1+x$ is not a square in $\Frac R$.
The simple root $1$ does not lift to $R$, proving that $R$
is nonhenselian \cite[\stackstag{04GF}]{Stacks}.

Finally, suppose that $\varphi:V\to R$ is a regular local
homomorphism from a DVR with uniformizer $\pi$.
By definition, $\varphi$ is flat with geometrically regular
fibres \cite[\stackstag{07BZ}]{Stacks}.
Since it is local, it is faithfully flat, hence injective,
and it induces an embedding
\[
 V/\pi V\hookrightarrow R/\mathfrak m=\mathbf F_3;
\]
see \cite[\stackstag{00HR}, \stackstag{05CK}]{Stacks}.
Therefore $V$ has mixed characteristic $(0,3)$, and
$3=u\pi^e$ for $u\in V^\times$ and $e\in\mathbf N^*$.
If $e\geq2$, then
\[
 0\ne\varphi(\pi)+3R\in R/3R,
 \qquad (\varphi(\pi)+3R)^e=0.
\]
To verify the inequality, membership
$\varphi(\pi)\in3R=\varphi(\pi)^eR$ would give
$1\in\varphi(\pi)^{e-1}R\subseteq\mathfrak m$ after
cancellation in the domain $R$.
This contradicts reducedness of $R/3R$.
If $e=1$, then
\[
 R\otimes_V(V/\pi V)=R/\varphi(\pi)R=R/3R
\]
is a regular fibre of $\varphi$, contradicting the singularity
of $R/3R$ already proved.
\end{proof}

\Needspace{12\baselineskip}
\begin{remark}[The coefficient hypothesis]\label{rem:coefficient-hypothesis}
The invertibility hypothesis in \Cref{thm:surface-gersten} cannot
be omitted in general. Let $\mathbf Z_3$ denote the ring of
$3$-adic integers. The ring
\[
 A=\mathbf Z_3[\![x,y]\!]/(3+x^2-y^3)
\]
is a complete regular local domain of dimension two, hence
excellent \cite[\stackstag{07QW}]{Stacks}, and
\[
 \ker\bigl(K_2(A;\Z/3)\longrightarrow
 K_2(\Frac A;\Z/3)\bigr)\ne0
\]
by \cite[\href{https://arxiv.org/html/2608.05005v2}{Theorem~1.1}]{FeldCounterexample}.
\end{remark}

\Needspace{13\baselineskip}
\section{Acknowledgment and AI disclosure}\label{sec:ai}

\subsection*{Acknowledgment}

I thank Fr\'ed\'eric D\'eglise and Morten L\"uders for helpful conversations.

\subsection*{AI use and exposition}

AI tools assisted with mathematical discussion and with drafting
and revising the manuscript. I have carefully audited the paper
line by line and vouch for its mathematical correctness.

At my request, the exposition gives explicit hypotheses, maps,
and intermediate calculations, and separates auxiliary arguments
into lemmas. Proofs of standard facts are included where they
make the dependencies easier to check. This level of detail is
intended to facilitate independent verification and future
formalization in Lean.

\end{document}